\documentclass{article}
\def\ICMLpreprint{1}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{float}
\usepackage{booktabs}
\usepackage{etoolbox}
\usepackage{natbib}
\usepackage{xcolor}
    \definecolor{BADRESULT}{rgb}{0.9, 0.13, 0.13}
    \definecolor{calpolypomonagreen}{rgb}{0.12, 0.3, 0.17}
    \definecolor{GOODRESULT}{rgb}{0.0, 0.42, 0.24}
\usepackage[hyperfootnotes=false]{hyperref}
\usepackage{xurl}
\ifdefined\ICMLpreprint
  \usepackage[preprint]{icml2027}
\else
  \usepackage{icml2027}
\fi
\ifdefined\ICMLpreprint
  \newcommand{\LeanLink}{The \texttt{Lean} code can be found at \url{https://github.com/AnastasisKratsios/Transformer_v_classical_algo}.}
  \newcommand{\CodeLink}{We provide the \href{https://github.com/AnastasisKratsios/Can-We-Efficiently-Audit-Transformers-}{\underline{experiment code on GitHub}}.}
  \newcommand{\CodeHome}{repository}
\else
  \newcommand{\LeanLink}{See \texttt{lean/} in the supplement.}
  \newcommand{\CodeLink}{See \texttt{experiments/} in the supplement.}
  \newcommand{\CodeHome}{supplement}
\fi
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots}
\usetikzlibrary{arrows.meta}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{remark}{Remark}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\G}{\mathbb G}
\newcommand{\pa}{\operatorname{pa}}
\newcommand{\Rep}{\mathcal R}
\newcommand{\DAG}{\operatorname{DAG}}
\newcommand{\Lin}{V_{\mathrm{in}}}

\newcommand{\LN}{\operatorname{LN}}
\newcommand{\At}{\operatorname{Attn}}
\newcommand{\sw}{\operatorname{Swish}}
\newcommand{\dd}{\mathrm d}
\newcommand{\e}{\mathrm e}

\newcommand{\df}{\mathrel{\overset{\mathrm{def}}{=}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rad}{r_\star}

\makeatletter
\renewenvironment{figure*}[1][t]{\@dblfloat{figure}[t]}{\end@dblfloat}
\makeatother

\AtBeginDocument{\ifcsdef{r@s:main}{\csletcs{r@sec:main}{r@s:main}}{}\ifcsdef{r@s:Prelims__ss:Algos}{\csletcs{r@s:Prelims__ss:Algos___sss:Circuits}{r@s:Prelims__ss:Algos}}{}}
\icmltitlerunning{Is Algorithmic Transformer Interpretability Even Possible?}
\begin{document}

\twocolumn[
    \icmltitle{\texorpdfstring{Is Algorithmic Transformer Interpretability Even Possible? \\
    {\color{GOODRESULT}Yes} and {\color{BADRESULT}No}. Accuracy Makes an Exponential Difference.}{Is Algorithmic Transformer Interpretability Even Possible? Yes and No. Accuracy Makes an Exponential Difference.}}
  \begin{icmlauthorlist}
    \icmlauthor{Anastasis Kratsios}{mcmaster,vector,fields}
  \end{icmlauthorlist}
  \icmlaffiliation{mcmaster}{McMaster University, Hamilton, Ontario, Canada}
  \icmlaffiliation{vector}{Vector Institute, Toronto, Ontario, Canada}
  \icmlaffiliation{fields}{Fields Institute, Toronto, Ontario, Canada}
  \icmlcorrespondingauthor{Anastasis Kratsios}{\mbox{kratsioa@mcmaster.ca}}
  \icmlkeywords{Transformers, hybrid Boolean--semialgebraic circuits, circuit complexity, approximate decompilation, surrogate models, Swish, formal verification}
  \vskip 0.3in
]
\printAffiliationsAndNotice{}

\begin{abstract}
It was recently shown that neural networks are powerful enough to efficiently reason through a broad range of classical algorithms. The inverse problem is therefore of critical interest for \textbf{AI safety}. \textit{Are small Transformers always tractably interpretable by classical algorithms?}

Concerningly, this paper answers this \textit{AI safety} question {\color{BADRESULT}negatively} in the worst case. We show that even small Transformers with $\Theta(L)$ parameters cannot, in general, be \textit{algorithmically interpreted} to high relative accuracy by hybrid Boolean--semialgebraic circuits without incurring an exponential cost of $\Theta(L2^L)$ gates in exact real arithmetic.

Unsettling as this may be, not all is lost. Our {\color{GOODRESULT}positive result} shows that if we are only interested in the \textit{broad strokes} of what these Transformers compute, then they can be accurately emulated by classical circuits at a doubly logarithmic per-token cost at modest accuracies. This is rather reassuring since faithfully reproducing every last detail of a production-scale LLM is perhaps not the objective of an interpretability audit.
\end{abstract}

\section{Introduction}
\label{s:Intro}

The core assumption underpinning the feasibility of many AI interpretability programs is that, with the correct lens, one can open up any trained large AI model (typically an LLM) and understand the internal reasoning.
Thus, AI interpretability research is constantly in search of its holy grail, namely, a set of tools which allow us to translate the programs computed by LLMs into programs which we understand in our own (nebulously defined) human language.   
However, is this research program even \textit{possible} under realistic \textit{computational budgets}?

This paper provides a simple and decisive set of 
{\color{BADRESULT}negative} and {\color{GOODRESULT}positive} 
answers to this question when \textit{algorithmic interpretability} is understood to mean any algorithm which can call and combine, as subroutines, any number of algorithms programmable using standard (classical) Boolean TCS~\cite{jukna2011extremal,jukna2012boolean}, pure dynamic programming~\cite{jukna2023tropical} algorithms, as well as virtually any numerical analysis algorithm on $\mathbb{R}^d$ (see \S~\ref{s:Prelims__ss:Algos___sss:Circuits} for a formal definition).  This notion of \textit{algorithmic interpretability} inverts the notion of neural algorithmic reasoning (NAR) re-popularized in the exact-real computation world in~\cite{velivckovic2021neural} but dating all the way back to Boolean computing questions in~\cite{mcculloch1943logical}; namely, it understands neural networks as trainable computers and not merely as flexible bases (e.g.\ in~\cite{bolcskei2019optimal}).  

Thus, our results study the \textit{inverse problem} to that considered by~\citet[Theorem~3.2]{real} and \citet[Theorem~1]{grid}, who substantiated the ``\textit{neural networks as trainable computers}'' ideology by proving that, under suitable hypotheses, an algorithm (circuit) computable using \textit{polylogarithmically many} tame low-level computations (gates) can be emulated by a neural network with \textit{polylogarithmically many} non-zero parameters by exploiting depth, concatenation, and affine maps.  While those results are exciting, as they imply that a wide range of architectures can execute classical algorithms, they \textbf{do not} guarantee the converse.  That is, they do not guarantee that we can \textbf{decode} any such architecture (esp.\ an LLM) in classical algorithmic terms.

Our main {\color{BADRESULT}negative} result (Theorem~\ref{thrm:BAD_SAAAD}) shows that there are LLMs, of virtually any size, which cannot be represented as circuits with powerful Boolean and general semi-algebraic gates to surgical accuracy without using {\color{BADRESULT}exponentially more gates} (low-level computational nodes). Thus, if an LLM is operating near system capacity it cannot be accurately represented as a classical algorithm.  
Note that, since this phenomenon holds for astronomically large LLMs and indeed for LLMs of virtually any size, this is \textit{a genuinely unavoidable barrier to algorithmically interpreting these models}.

While this seems to imply that algorithmic interpretability of LLMs is impossible, this is \textit{not the case} since, when one thinks of interpreting an algorithm, they typically understand what it is doing in \textit{broad strokes}.  
This is where our main {\color{GOODRESULT}positive} result (Theorem~\ref{thrm:happpyyyy}) comes in. It states that if we are not interested in a super-fine-grained representation -- likely only of abstract mathematical interest -- then every such LLM can be accurately represented in algorithmic terms while incurring at most a \textit{double-logarithmic cost} per token! 

\paragraph{How Can Both of These Results be Simultaneously True?}
Indeed, these results can coexist at the same $5\%$ relative tolerance. What makes an exponential difference is how small an output we insist on resolving to this accuracy.

\subsection{AI Safety TLDR}
\paragraph{{\color{GOODRESULT}Feasibility of Broad Algorithmic Interpretation}}
The TLDR for AI Safety is that the LLMs we construct can indeed be decoded into combinations of standard semi-algebraic, Boolean, and tropical algorithms with roughly no computational overhead.  Below a fixed threshold $\tau>0$, we allow an absolute error of $\tau/20$.  Thus, if we can interpret those classical algorithms, then any such representation is an \textit{interpretation of these LLMs}.  Critically, these interpretations remain feasible as the LLMs scale, since they use roughly as many gates as the LLMs have parameters -- up to double-log factors.  

\paragraph{{\color{BADRESULT}Barriers to Fine-Grained Audits}}
The downside is that if a particular AI Safety application needs us to conduct a \textit{fine-grained audit} of a Transformer, then such an audit may easily be impossible.



\begin{figure*}[t]
\centering
\definecolor{wirec}{HTML}{3A3A3A}
\definecolor{varc}{HTML}{C49A1C}\definecolor{varf}{HTML}{FFF2CC}
\definecolor{latc}{HTML}{6C8EBF}\definecolor{latf}{HTML}{DAE8FC}\definecolor{latb}{HTML}{1F2F6B}
\definecolor{comc}{HTML}{9673A6}\definecolor{comf}{HTML}{E9DFEE}\definecolor{comb}{HTML}{7A4E92}
\definecolor{boxc}{HTML}{A0A0A0}\definecolor{boxf}{HTML}{F5F5F5}
\definecolor{goodc}{HTML}{009E73}\definecolor{goodf}{HTML}{E2F4EC}\definecolor{goodd}{HTML}{00795A}
\definecolor{Forward}{HTML}{00685D}
\definecolor{DiagramInk}{HTML}{4B176D}
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  >={Stealth[length=4pt,width=3.2pt]},
  wire/.style={->,draw=wirec,line width=0.6pt},
  dwire/.style={->,draw=wirec,dashed,dash pattern=on 2.5pt off 1.8pt,line width=0.65pt},
  nb/.style={circle,line width=0.7pt,inner sep=0pt,minimum size=0.54cm},
  var/.style={nb,draw=varc,fill=varf},
  lat/.style={nb,draw=latc,fill=latf,minimum size=0.50cm},
  com/.style={nb,draw=comc,fill=comf,minimum size=0.56cm},
  outnode/.style={circle,draw=wirec,dashed,line width=0.65pt,minimum size=0.80cm,inner sep=0pt},
  grp/.style={rounded corners=5pt,line width=1.05pt},
  grplab/.style={font=\scriptsize\bfseries,align=center},
  tag/.style={circle,draw=comb,fill=white,line width=0.6pt,inner sep=0.4pt,minimum size=0.40cm,font=\scriptsize},
  expbadge/.style={circle,draw=goodd,fill=white,text=goodd,line width=0.75pt,inner sep=0.4pt,minimum size=0.44cm,font=\scriptsize\bfseries},
]
\begin{scope}
\node[anchor=west,font=\small\bfseries,text=DiagramInk] at (0,6.55) {(a) Hybrid Boolean--semialgebraic circuit ($\G$)};

\draw[grp,draw=boxc,fill=boxf,line width=0.8pt,rounded corners=9pt] (1.18,0.15) rectangle (7.32,6.08);

\draw[grp,draw=varc] (0.02,1.68) rectangle (0.70,4.52);
\node[grplab,text=varc!70!black] at (0.36,4.74) {Variables};
\node[var] (x1) at (0.36,4.05) {$x_1$};
\node[var] (x2) at (0.36,3.10) {$x_2$};
\node[var] (x3) at (0.36,2.15) {$x_3$};

\draw[grp,draw=latb] (1.36,0.42) rectangle (2.04,5.42);
\node[grplab,text=latb] at (1.70,5.74) {Latent\\[-1pt]variables};
\node[lat] (l1) at (1.70,4.98) {$x_1$};
\node[lat] (l2) at (1.70,4.18) {$x_2$};
\node[lat] (l3) at (1.70,3.38) {$x_3$};
\node[lat] (l4) at (1.70,2.58) {$x_1$};
\node[lat] (l5) at (1.70,1.78) {$x_2$};
\node[lat] (l6) at (1.70,0.98) {$x_3$};

\draw[dwire] (x1) to[out=22,in=180] (l1);
\draw[dwire] (x1) to[out=-30,in=168] (l4);
\draw[dwire] (x2) to[out=22,in=180] (l2);
\draw[dwire] (x2) to[out=-28,in=170] (l5);
\draw[dwire] (x3) to[out=24,in=180] (l3);
\draw[dwire] (x3) to[out=-24,in=180] (l6);

\draw[grp,draw=comb] (2.34,0.42) rectangle (7.14,5.42);
\node[grplab,text=comb] at (4.74,5.72) {Computation nodes (gates from $\G$)};

\node[com] (g1) at (2.86,4.66) {$g_1$};
\node[com] (g2) at (2.86,3.52) {$g_2$};
\node[com] (g3) at (2.86,2.38) {$g_3$};
\node[com] (g4) at (2.86,1.18) {$g_4$};

\node[com] (g5) at (4.08,4.32) {$g_5$};
\node[com] (g6) at (4.08,2.95) {$g_6$};
\node[com] (g7) at (4.08,1.56) {$g_7$};

\node[com] (g8)  at (5.32,4.32) {$g_8$};
\node[com] (g9)  at (5.32,2.95) {$g_9$};
\node[com] (g10) at (5.32,1.56) {$g_{10}$};

\node[com] (g11) at (6.52,2.95) {$g_{11}$};

\draw[wire] (l1) -- (g1);
\draw[wire] (l1.15) .. controls (2.55,5.34) and (3.45,5.34) .. (g5.115);
\draw[wire] (l2) -- (g1);
\draw[wire] (l2) -- (g2);
\draw[wire] (l3) -- (g2);
\draw[wire] (l3) -- (g4);
\draw[wire] (l4) -- (g3);
\draw[wire] (l5) -- (g4);
\draw[wire] (l6) -- (g4);

\draw[wire] (g1) -- (g5);
\draw[wire] (g1) -- (g6);
\draw[wire] (g2) -- (g5);
\draw[wire] (g2) -- (g6);
\draw[wire] (g3) -- (g6);
\draw[wire] (g4) -- (g7);

\draw[wire] (g5) -- (g8);
\draw[wire] (g5) -- (g9);
\draw[wire] (g6) -- (g9);
\draw[wire] (g7) -- (g9);
\draw[wire] (g7) -- (g10);

\draw[wire] (g8)  -- (g11);
\draw[wire] (g9)  -- (g11);
\draw[wire] (g10) -- (g11);

\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g1.45)   {$\times$};
\node[tag,yshift=0.06cm]                at (g2.95)   {$+$};
\node[tag,xshift=0.04cm,yshift=-0.04cm] at (g3.-45)  {$x^{r}$};
\node[tag,xshift=0.04cm,yshift=-0.04cm] at (g4.-45)  {$\max$};
\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g5.45)   {$+$};
\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g6.45)   {$\times$};
\node[tag,xshift=0.04cm,yshift=-0.04cm] at (g7.-45)  {$\sqrt[\ell]{x}$};
\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g8.45)   {$1/x$};
\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g9.45)   {$\max$};
\node[tag,xshift=0.04cm,yshift=-0.04cm] at (g10.-45) {$|\cdot|$};
\node[tag,xshift=0.04cm,yshift=0.04cm]  at (g11.45)  {$+$};

\node[outnode] (outa) at (7.92,2.95) {$f(x)$};
\draw[dwire] (g11) -- (outa);
\end{scope}

\begin{scope}[xshift=11.70cm,text=DiagramInk,
  rowmap/.style={draw=DiagramInk!70,fill=DiagramInk!5,rounded corners=3pt,
    line width=0.7pt,inner sep=2pt,minimum width=0.70cm,minimum height=0.53cm},
  stage/.style={rowmap,fill=white,minimum width=2.48cm,minimum height=0.58cm},
  flow/.style={wire,draw=DiagramInk,line width=0.75pt},
  zoom/.style={draw=DiagramInk!55,densely dashed,line width=0.55pt}]
\node[anchor=west,font=\small\bfseries] at (0,6.55) {(b) Pre-LN Swish Transformer};
\node[var,draw=DiagramInk,fill=DiagramInk!6] (tx) at (0.36,5.75) {$x_i$};
\node[rowmap] (tembed) at (1.55,5.75) {$E$};
\node[rowmap,minimum width=1.65cm,fill=DiagramInk!13] (tstack) at (3.23,5.75) {$L$ blocks};
\node[rowmap] (tread) at (4.91,5.75) {$R$};
\node[inner sep=1.5pt] (tout) at (6.22,5.75) {$S_n(x_i)$};
\draw[flow] (tx) -- (tembed);
\draw[flow] (tembed) -- (tstack);
\draw[flow] (tstack) -- (tread);
\draw[flow] (tread) -- (tout);
\draw[zoom] (tstack.south west) -- (0.30,4.95);
\draw[zoom] (tstack.south east) -- (6.40,4.95);
\draw[grp,draw=DiagramInk!60,fill=DiagramInk!3,line width=0.8pt,rounded corners=9pt]
  (0.02,0.15) rectangle (6.70,4.95);
\node[font=\footnotesize\bfseries] at (3.36,4.60) {Block $j+1$ with attention disabled};
\node[inner sep=1.5pt] (tstate) at (0.70,3.59) {$[X^{(j)}]_i$};
\node[stage] (tnorm) at (3.04,3.59) {$\LN_\eta$};
\node[stage] (ta) at (3.04,2.66) {$A^{(j)}(\cdot)+b^{(j)}$};
\node[stage,draw=DiagramInk,fill=DiagramInk!13,line width=0.95pt,
  minimum height=0.72cm,minimum width=2.90cm] (tswish) at (3.04,1.68) {$\sw(t)=\dfrac{t}{1+\e^{-t}}$};
\node[expbadge,xshift=-0.22cm,draw=DiagramInk,text=DiagramInk] at (tswish.west) {$\e^t$};
\node[stage] (tb) at (3.04,0.70) {$B^{(j)}(\cdot)+c^{(j)}$};
\node[nb,draw=DiagramInk,fill=white,minimum size=0.45cm] (tadd) at (4.88,0.70) {$+$};
\node[inner sep=1pt] (tnext) at (6.03,0.70) {$[X^{(j+1)}]_i$};
\draw[flow] (tstate) -- (tnorm);
\draw[flow] (tnorm) -- (ta);
\draw[flow] (ta) -- (tswish);
\draw[flow] (tswish) -- (tb);
\draw[flow] (tb) -- (tadd);
\draw[flow] (tadd) -- (tnext);
\fill[DiagramInk] (1.48,3.59) circle (0.043);
\draw[flow,rounded corners=3pt] (1.48,3.59) -- (1.48,4.14) -- (4.88,4.14) -- (tadd.north);
\node[anchor=west,font=\scriptsize\itshape] at (4.91,2.66) {residual};
\end{scope}

\begin{scope}[line cap=round,>={Stealth[length=6.4pt,width=5pt]}]
\node[text=Forward,font=\small\bfseries] at (9.53,5.94) {Compilation};
\node[font=\footnotesize\bfseries] at (9.53,5.46)
 {\href{https://arxiv.org/pdf/2606.26705v2\#page=15}{\textcolor{Forward}{\cite{real}}}};
\draw[->,draw=Forward,line width=1.25pt] (7.58,4.47) .. controls (8.63,5.32) and (10.43,5.32) .. (11.48,4.47);
\node[text=Forward,font=\small] at (9.53,4.35) {$O_{\mathcal C}(\log(1/\varepsilon))$};
\node[text=Forward,font=\footnotesize] at (9.53,3.93) {nonzero parameters};
\node[text=DiagramInk,font=\small\bfseries] at (9.53,2.38) {Decompilation};
\node[text=DiagramInk,font=\footnotesize] at (9.53,1.93)
 {\hyperref[thrm:BAD_SAAAD]{\textcolor{DiagramInk}{Theorem~\ref*{thrm:BAD_SAAAD} [this paper]}}};
\draw[->,draw=DiagramInk,line width=1.25pt] (11.48,1.64) .. controls (10.43,0.84) and (8.63,0.84) .. (7.58,1.64);
\node[text=DiagramInk,font=\small] at (9.53,0.70) {$\Theta(2^L)$};
\node[text=DiagramInk,font=\footnotesize] at (9.53,0.28) {positive-cost gates};
\end{scope}
\end{tikzpicture}}
\caption{\textbf{(a) Forward direction (Circuit-to-LLM).} For a fixed admissible $\G_0$-circuit $\mathcal C$, the bound of \citet[Theorem~3.2]{real} extends to a Transformer with $O_{\mathcal C}(\log(1/\varepsilon))$ nonzero parameters at uniform absolute error $\varepsilon$ (Appendix~\ref{app:forward}).\hfill\\
\textbf{(b) Inverse direction (LLM-to-Circuit).} For every $L\ge9$, the one-token Swish Transformer in the proof of Theorem~\ref{thrm:BAD_SAAAD} has $L$ blocks and requires $\Theta(2^L)$ positive-cost gates at uniform relative error $\varepsilon=1/20$ on $[0,1/2]$. Thus a Transformer with zero attention can be exponentially more compact than any hybrid Boolean--semialgebraic circuit meeting this guarantee.}
\label{fig:gates}
\end{figure*}




\subsection{Related Work}
\label{s:Intro__ss:RelatedWork}
\subsubsection{Relation to Complexity Theory}
\label{s:Intro__ss:ComplexityTheory}
The separation between the $\operatorname{TC}^0$ (Majority) and $\operatorname{AC}^0$ (AND, OR, NOT) classes proven in~\cite{hastad1987computational} has long implied the potential efficiency of neural networks for solving \textbf{Boolean}, i.e.\ $\{0,1\}^B$ to $\{0,1\}$, computational problems, with work dating back to~\citep{maass1991computational,bartlett1993lower,
maass1994comparison,maass1997bounds,anthony1999neural} for perceptrons and more recently rediscovered by~\cite{feng2024rethinking,li2024chain} for Transformers.  We underscore that all of these are \textit{discrete}, in fact Boolean, computational questions and not real-valued.

\citet{benor1983} used the number of connected components of a set to lower-bound the height of algebraic computation trees deciding membership in that set. \citet{grigoriev1995} characterized the minimum total number of root extractions and exponentiations needed to compute certain algebraic functions exactly. For Transformers, \citet[Theorem~5.1]{saha2026} proved lower bounds for exact evaluation even when arithmetic circuits have access to both $\exp$ and $\log$ gates.

\citet{bshouty1997tight} proved that approximating $\sqrt{x}$ on $[1,2]$ takes depth $\Theta(\log\log(1/\varepsilon))$ in their arithmetic model even with unrestricted yes/no queries. \citet{cucker1999approximation} proved lower bounds for approximating piecewise polynomials by algebraic computation trees. \citet{ahrendt1999fast} reports an $\Omega(\log m)$ arithmetic lower bound for $\exp$ at relative error $O(2^{-m})$. Here we fix the relative tolerance and vary $n$ in $(1-p)^n$.

\subsubsection{From Compilation to Decompilation}
\label{s:Intro__ss:FurtherRelatedWork}
Neural networks emulate classical circuits exactly at finite precision~\cite{grid} and to prescribed accuracy over the reals~\cite{real}. The former result uses ReLU-MLPs, while the latter assumes an admissible activation dictionary and gives bounds that depend on circuit depth and gate type.
Related work compares activation expressivity~\cite{dasgupta1993,tang} and neural--rational translation costs~\cite{telgarsky2017rational,boulle2020rational}.
Other approaches include local linear explanations \citep{ribeiro2016why}, exact descriptions of piecewise-linear networks \citep{chu2018exact} and their tropical structure \citep{zhang2018tropical}. Our question concerns a single surrogate with a uniform guarantee over the entire domain.

By Strassen's degree bound, evaluating $(1-p)^n$ exactly requires $\Omega(\log n)$ arithmetic operations~\cite{strassen1973}, whereas on $[0,1]$, rational degree independent of $n$ suffices for any fixed positive absolute tolerance~\cite{nakatsukasa2018powers}. For exact arithmetic, the $\Omega(H\log n)$ bound for $H$ independent powers goes back to Strassen. Our proof uses the polynomial dimension argument of \citet{smolensky1996} (see also \citealp{sudan2012powers}) and extends the bound to relative approximation with free predicates.
In contrast, achieving $5\%$ relative error on $[0,1/2]$ costs $\Theta(\log n)$ positive-cost gates in $\G$ even with free arbitrary predicates (Lemmas~\ref{lem:overview_algebraic} and~\ref{lem:overview_variation}), while a one-token Swish stack (attention disabled) matches this accuracy in $O(\log\log n)$ scalar operations; the $\Theta(\log n)$ bound persists when targeting the stack itself (Lemma~\ref{lem:overview_decompilation}).


\subsection{Organization of Paper}
\label{s:Intro__ss:PaperOrg}

Section~\ref{sec:defs} covers the formal definitions of a $\mathbb{G}$-circuit and a pre-normalized Swish Transformer. Section~\ref{sec:main} presents our main exponential separation, the effect of a tolerance, and an overview of the proof (Section~\ref{sec:proof}). Section~\ref{sec:numerics} validates the construction numerically and tests fitted surrogate models. Section~\ref{sec:conclusion} concludes.

Appendix~\ref{app:lower} illustrates each of the first four lemmas before its statement and proof. Appendix~\ref{app:check} describes the scope of the \texttt{Lean}~4 formalization.
\LeanLink{} \CodeLink

\section{Preliminaries}\label{sec:defs}
All sizes are nonuniform. The exponent $n$ indexes a computation with sole input $p$. Constants may depend on $n$ or $\eps$. Their bit lengths are unrestricted.

\subsection{Hybrid Boolean--Semialgebraic Circuits}
\label{s:Prelims__ss:Algos}

We call $\G$-circuits \emph{hybrid Boolean--semialgebraic} because every unit-cost gate has a semialgebraic graph, whereas arbitrary Boolean predicates are free (so the full circuit need not have a semialgebraic graph). This gate set subsumes ReLU networks via $\operatorname{ReLU}(t)=\max\{0,t\}$, decision trees and rule lists via selectors, and piecewise-rational surrogates via arithmetic and guarded division.


\subsubsection{Low-Level Operations: Gates}
\label{s:Prelims__ss:Algos___sss:Gates}

Fix integers $k\ge2$ and $r_\star\ge1$. Here $\G_0$ consists of the unit-cost operations in Table~\ref{tab:primitive-operations} except the real selector, each restricted to its stated domain. Then $\mathbb{G}$ consists of $\mathbb{G}_0$ together with all predicates $h:\R^a\to\{0,1\}$ for any arity $a\in\mathbb N_{\ge1}$, as well as the conditional connective
\[
 \operatorname{IF}(b,u,v)=
 \begin{cases}u& \mbox{: if }b=1,\\v&
 \mbox{: if }
 b=0.\end{cases}
\]
\begin{table}[t]
\centering
\caption{Primitive operations in $\G$ and their costs.}
\label{tab:primitive-operations}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\columnwidth}{@{\extracolsep{\fill}}llc@{}}
\toprule
Gate & Operation & Cost \\
\midrule
Constant & $u\mapsto c,\quad c\in\R$ & 1 \\
Projection & $(u_1,\ldots,u_a)\mapsto u_j$ & 1 \\
Arithmetic & $\sum_{i=1}^a u_i,\quad \prod_{i=1}^a u_i$ & 1 \\
Reciprocal & $u^{-1},\quad u\ne 0$ & 1 \\
Tropical & $\max_{1\le i\le a}u_i,\quad |u|$ & 1 \\
Power & $u^\ell$ & 1 \\
Radical & $\sqrt[\ell]{u}$ (odd), $\sqrt[\ell]{|u|}$ (even) & 1 \\
Real selector & $\operatorname{IF}(b,u,v)$ & 1 \\
\midrule
Predicate & $h:\R^a\to\{0,1\}$ & 0 \\
Comparison & $\le,\quad =$ & 0 \\
Boolean & $\mathrm{AND},\,\mathrm{OR},\,\mathrm{NOT},\,\mathrm{MAJ}$ & 0 \\
Bit selector & $\operatorname{IF}(b,b_1,b_2)$ & 0 \\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\columnwidth}
\footnotesize
Sums, products and maxima have $a\le k$ inputs.
Powers and radicals have $\ell\in\{1,\ldots,r_\star\}$.
Predicates have arbitrary finite fan-in and include the last
three rows. Division uses a reciprocal and a product.
\end{minipage}
\end{table}

\subsubsection{High-Level Computation: Circuits}

We follow the real-valued computation formalism of \citep[Sections~2.3.1--2.3.3, Definition~2.6, pp.~11--13]{real}.
Namely, we fix an input space dimension $d\in \mathbb{N}_+$, an output dimension $D\in \mathbb{N}_+$, and a non-empty domain $U\subseteq \mathbb{R}^d$ where computation ``happens''.

\paragraph{Computational Graphs}
In what follows, we write $\operatorname{DAG}_{d_0,D}$ to denote the computational graphs of any of our algorithms mapping $d$ inputs to $D$ outputs using $d_0$ latent variables.  More precisely, it denotes the set of weakly connected\footnote{I.e.\ whose underlying graph is connected.} directed acyclic graphs (DAGs) $(V,E)$ with vertices indexed by $\mathbb{N}_+$ having $d_0$ sources (nodes in $V$ with in-degree $0$) $V_{\rm in}\subseteq V$ and $D$ sinks (i.e.\ nodes in $V$ with out-degree $0$) $V_{\rm out}\subseteq V$, with finite vertex set $V$.  Here, we recall that the set of parents of any given node $v\in V$, $\pa(v)=\{u\in V:(u,v)\in E\}$, consists of all nodes which have a directed edge (in $E$) pointing into $v$. Fix orderings $i_1,\ldots,i_{d_0}$ of the sources, $u_1,\ldots,u_D$ of the sinks, and $v_1,\ldots,v_{a_v}$ of the parents of each non-source node $v$.

\paragraph{$\mathbb{G}$-Circuits}

In this paper, a $\mathbb{G}$-circuit with $d_0\in \mathbb{N}_+$ latent variables consists of a triple $\mathcal{C}=(V,E,\mathcal{G})$ of a (computational graph) DAG $(V,E)\in \operatorname{DAG}_{d_0,D}$ and a set of gates $\mathcal{G}=(g_v)_{v\in V}$ formalizing how ``elementary computation is distributed throughout the algorithm''.  We only require two natural compatibility conditions.  1) Computations at sources are the identity, i.e.\ if $v\in\Lin$, then $g_v(x)=x$ for all $x\in \mathbb{R}$.
2) Every non-source node computes using exactly the inputs fed into it by the computational graph, i.e.\ if $v\in V\setminus V_{\rm in}$, then $g_v\in\G$ and $g_v:U_v\subseteq \mathbb{R}^{a_v}\to \mathbb{R}$ with $U_v$ non-empty and $a_v=\#\pa(v)$.

\paragraph{$\mathbb{G}$-Computation}

A map $f:U\to\R^D$ is $\G$-\textit{realizable} (or $\G$-computable) if, for every $\varepsilon,M>0$, there exist a $\G$-circuit $\mathcal C=(V,E,\mathcal G)$ with $(V,E)\in\DAG_{d_0,D}$ and a \textit{lifting channel} $\Pi\in\{0,1\}^{d_0\times d}$ with $\Pi\mathbf1_d=\mathbf1_{d_0}$ such that
\[
 \sup_{x\in U\cap[-M,M]^d}\big\|\Rep_\Pi[\mathcal C](x)-f(x)\big\|_\infty\le\varepsilon.
\]
The lift copies or deletes input coordinates. On $U\cap[-M,M]^d$, we define the output recursively by
\begin{align}
    \label{eq:computation_finished}
 \Rep_{\Pi}[\mathcal C](x)& =(x^{(u_j)})_{j=1}^D,
\\
\label{eq:computation_recursive}
 x^{(v)}& =g_v(x^{(v_1)},\ldots,x^{(v_{a_v})}),
\\
\label{eq:base_variables}
 (x^{(i_j)})_{j=1}^{d_0}
 & =
 \Pi x,\qquad
 \Pi_{ja}=\mathbf1_{\{a=\pi(j)\}}
,
\end{align}
provided that the natural compositional condition holds: in topological order, for every $v\notin\Lin$
\begin{equation*}\tag{Comp}\label{eq:compatability}
 (x^{(v_1)},\ldots,x^{(v_{a_v})})\in\operatorname{dom}(g_v)
.
\end{equation*}

\paragraph{$\mathbb{G}$-Complexity Classes}
The \textit{depth}, or number of required \textit{sequential computations}, at a node $v\in V$ is $\ell(v)=0$ on $\Lin$ and
\[
\ell(v)=1+\max_{u\in\pa(v)}\ell(u)
\]
elsewhere.  Put $\Delta_{\mathcal C}=\max_v\ell(v)$.  The \textit{width} or number of \textit{parallel computations} is $\Upsilon_{\mathcal C}=\max_{j\ge1}\#\{v:\ell(v)=j\}$.
We may now quantify the complexity of a $\mathbb{G}$-realizable function:
For fixed $\G$, $f:U\to\R^D$ belongs to $\operatorname{G}_{d_0}^{\Delta,\Upsilon}(U)$ if some $(\Pi,\mathcal C)$ as above satisfies $\Delta_{\mathcal C}\le\Delta$, $\Upsilon_{\mathcal C}\le\Upsilon$ and $\Rep_{\Pi}[\mathcal C]|_U=f$.
To formalize approximate complexity, we define the computational cost of a lifting channel $\Pi$ and a $\G$-circuit $\mathcal C$ as
\begin{equation}
\label{eq:wired-cost}
    G(\Pi,\mathcal C)
    \df \|\Pi\|_0+s_{\mathcal C}
    =d_0+s_{\mathcal C},
\end{equation}
where $s_{\mathcal C}$ denotes the number of positive-cost gates
in $\mathcal C$, according to Table~\ref{tab:primitive-operations}.

We measure approximation error relative to each output's magnitude. In both definitions below, we adopt the convention $\min\varnothing=+\infty$.
\begin{definition}[Relative $\mathbb{G}$-Complexity]
\label{defn:complexity_class__approx__rel}
For $f:U\to(0,\infty)$ and $\varepsilon\ge0$, the \textit{relative $\G$-complexity} $\operatorname{Work}^{\G}_{\mathrm{rel}}(f,U,\varepsilon)$ is the minimum of~\eqref{eq:wired-cost} over all $(\Pi,\mathcal C)$ satisfying
\[
    \sup_{x\in U}
    \left|\frac{\Rep_\Pi[\mathcal C](x)}{f(x)}-1\right|
    \leq \varepsilon.
\]
\end{definition}

As discussed in~\cite{real}, the vast majority of classical algorithms in numerical analysis and in theoretical computer science can be expressed as $\mathbb{G}$-circuits using the above gates $\mathbb{G}$.  These range from the FFT and sparse regression against spline wavelets to pure dynamic programming on graphs (e.g.\ TSP or APSP).

For multivariate targets $f:U\to(0,\infty)^H$, we define $\operatorname{Work}^{\G:(H)}_{\mathrm{rel}}(f,U,\varepsilon)$ as the minimum of~\eqref{eq:wired-cost} over all $(\Pi,\mathcal C)$ satisfying
\[
    \sup_{x\in U}\max_{1\le i\le H}
    \left|
        \frac{(\Rep_\Pi[\mathcal C](x))_i}{f_i(x)}-1
    \right|
    \le\varepsilon.
\]
In particular, $\operatorname{Work}^{\mathbb{G}:(1)}_{\rm{rel}}=\operatorname{Work}^{\mathbb{G}}_{\rm{rel}}$.

\subsection{Transformer Blocks}

In this paper, we consider a simple transformer block/stack with the typical Swish activation used in practice.  That is,
for $X\in\R^{N\times d}$, read $[X]_i$ as a column. With $Q,K\in\R^{d_{\mathrm{key}}\times d}$, $V\in\R^{d_{\mathrm{out}}\times d}$ and $\lambda>0$, set
\[
\begin{aligned}
 s_{ij}&\df\frac{\lambda}{\sqrt{d_{\mathrm{key}}}}
                \langle Q[X]_i,K[X]_j\rangle,\\
 [\At(X\mid Q,K,V,\lambda)]_i
 &\df\frac{\sum_{j=1}^N\e^{s_{ij}}V[X]_j}{\sum_{j=1}^N\e^{s_{ij}}}.
\end{aligned}
\]
For $x^\circ=x-\mathbf1\sum_i x_i/d$ and $\eta>0$, define
\[
 \LN_\eta x=\frac{x^\circ}{\sqrt{\eta+\|x^\circ\|_2^2/d}},\quad
 \sw(t)=\frac{t}{1+\e^{-t}}.
\]

\begin{definition}[Transformer]\label{def:t}
Fix $N,d,L\in\mathbb N_+$ and $\eta>0$.
An $L$-block \textit{Transformer} with $N$ tokens and embedding
dimension $d$ is a map $T_\theta:U\subseteq\R^{d_{\mathrm{in}}}\to\R^D$
of the form $T_\theta(x)=R(X^{(L)})$, where $X^{(0)}=E(x)$,
$E$ and $R$ are affine embedding and readout maps, respectively,
and, for $j=0,\ldots,L-1$,
\begin{equation}\label{eq:block}
\begin{aligned}
 Z^{(j)}
 &\df \At(\LN_\eta X^{(j)}
 \mid Q^{(j)},K^{(j)},V^{(j)},1),\\
 Y^{(j)}
 &\df X^{(j)}+O^{(j)}Z^{(j)},\\
 U^{(j)}
 &\df A^{(j)}\LN_\eta Y^{(j)}+b^{(j)},\\
 X^{(j+1)}
 &\df Y^{(j)}+B^{(j)}[\sw\bullet U^{(j)}]+c^{(j)}
\end{aligned}
\end{equation}
where all matrices and biases have compatible dimensions,
affine transformations and normalization within each block act
row-wise, and $\bullet$ denotes coordinate-wise application.
\end{definition}
We call each update~\eqref{eq:block} a \textit{Transformer block}
and permit either residual branch to vanish.
\begin{definition}[Transformer complexity]
\label{def:transformer_complexity}
The \textit{size} of a Transformer $T_\theta$ is
$\operatorname{Size}(T_\theta)\df\|\theta\|_0$,
where $\theta$ collects all coefficients of its affine maps,
including biases, embedding and readout maps.
Parameters shared across tokens are counted once.

The \textit{work} of $T_\theta$ is
$\operatorname{Work}(T_\theta)\df\#V_{\mathrm{op}}(T_\theta)$,
where $V_{\mathrm{op}}(T_\theta)$ denotes the set of computation
vertices in the scalar computational graph obtained by expanding
its forward pass into the elementary operations
\[
    \mathbb{G}_{\mathrm{T}}
    \df
    \left\{
        +,-,\times,
        (\cdot)^{-1},
        \sqrt{\cdot},
        \exp
    \right\}.
\]
Each operation has unit cost, with binary arithmetic operations
and unary nonlinear operations. Input and parameter access,
copying and fan-out are free. Zero coefficients and identically
vanishing branches are omitted.
\end{definition}

\section{Main Theorems}
\label{s:main}

We now provide our paper's main theoretical results.  
\subsection{{\color{BADRESULT}Negative} Result}
\label{s:main__ss:negative}
We begin with our negative result, which shows the exponential barrier to algorithmically decoding a Transformer stack at high accuracy, meaning that fine-grained auditing is impossible at scale.

\begin{theorem}[{\color{BADRESULT}{Negative Result}}]
\label{thrm:BAD_SAAAD}
Fix $k\ge 2$, $r_\star\ge 1$, and $\eta>0$.
For every number of blocks $9\le L\in\mathbb{N}_+$,
there exists a Transformer
$T_L:[0,1/2]^L\to(0,\infty)^L$
with $H=L$ tokens, embedding dimension six,
and $P_L=20L-11$ non-zero coefficients,
whose forward pass takes $W_L=\Theta(L^2)$ work,
such that the minimum computational cost
\[
 G_L\df
 \operatorname{Work}^{\G:(L)}_{\rm rel}
 \left(T_L,[0,1/2]^L,\tfrac{1}{20}\right)
\]
of a $\G$-circuit emulating $T_L$ with at most
$5\%$ uniform relative error satisfies
\[
 \frac{G_L}{P_L}=\Theta(2^L)
 \quad\mbox{and}\quad
 \frac{G_L}{\max\{P_L,W_L\}}=\Theta(2^L/L).
\]
Moreover, $T_L$ uses at most four Swish units
per block and has all attention branches disabled.
\end{theorem}

To state the next two results cleanly, set $J\df[0,1/2]$, define $F_n(p)\df(1-p)^n$ on $J$ for any integer $n\ge2$, and let $S_n:J\to(0,\infty)$ denote the one-token Swish Transformer from Lemma~\ref{lem:overview_realization} approximating $F_n$ to $5\%$ relative error (whose $L$-token parallel copy at $n=2^{2^{L-2}}$ is $T_L$). The following proposition shows that the computational cost of algorithmic interpretation scales linearly with the number of tokens.

\begin{proposition}[Direct Sum]
\label{prop:parallel_decompilation}
In the setting of Theorem~\ref{thrm:BAD_SAAAD}, let $n\ge2$ and $H\ge1$ be arbitrary integers. For $f=S_n$ or $f=F_n$, put $f_H(x)\df(f(x_i))_{i=1}^H$. Then
\[
 \operatorname{Work}^{\G:(H)}_{\rm rel}
 (f_H,J^H,\tfrac1{20})=\Theta(H\log n).
\]
\end{proposition}

Now, we balance things off with the good news.

\subsection{{\color{GOODRESULT}Positive} Result}
\label{s:main__ss:good}

Our main positive result implies that, if we permit a transition from relative to absolute error whenever $f$ takes values below a threshold $\tau>0$, then $f$ can be faithfully represented by a circuit at a cost of at most $\mathcal{O}(\log\log(1/\tau))$ gates per token (as $\tau\downarrow0$).
More precisely, the result provides a hybrid absolute/relative error guarantee, with absolute error for small values and relative error for large values of the target Transformer $f$, where the transition occurs at $\tau$.

\begin{theorem}[{\color{GOODRESULT}Positive Result}]
\label{thrm:happpyyyy}
In the setting of Proposition~\ref{prop:parallel_decompilation}, let $f=S_n$ or $f=F_n$.
For every threshold $0<\tau\le 1$, let $G_\tau(n,H;f)$ be the minimum $\G$-circuit cost satisfying: for every $x\in J^H$ and $i=1,\ldots,H$
\begin{equation}
\label{eq:relative_decompilation__meaning}
 |g_i(x)-f(x_i)|
 \le\tfrac1{20}\max\{f(x_i),\tau\}
.
\end{equation}
Then, uniformly in $n,H,\tau$, we have
\begin{equation}
\label{eq:floor}
G_\tau(n,H;f)\in
\Theta\big(
    H\log(2+\min\{n,\log(1/\tau)\})
\big).
\end{equation}
\end{theorem}

\begin{remark}
\label{rem:nosoftmax}
While the transformer in Theorems~\ref{thrm:BAD_SAAAD} and~\ref{thrm:happpyyyy} intentionally deactivates attention, one can still reproduce the same result with attention switched on with a slightly more complicated argument.  See Theorem~\ref{thm:active-head} in Appendix~\ref{app:active-head} of our paper for more secondary, and purely technical, details of this nature.
\end{remark}

\subsection{Discussion}
\label{s:main__ss:discussion}

\paragraph{Free predicates and dynamic range.}
In $\G$, \textit{every} binary classifier is free, so arbitrary decision trees and rule lists incur zero gate cost. The exponential barrier in Theorem~\ref{thrm:BAD_SAAAD} therefore has nothing to do with discrete branching logic. Conversely, free predicates allow any positive function of $d$ inputs taking finite binary64 values to be emulated to $5\%$ relative error in at most $d+44$ gates: predicates simply output the bits of a rounded value, leaving the circuit only to assemble them (Appendix~\ref{app:floor-proof}). The huge dynamic range spanned by $T_L$ in exact real arithmetic is thus essential to the separation.

\paragraph{Role of $\exp$.}
With unit-cost $\exp$ and $\log$ gates, $F_n(p)=\exp(n\log(1-p))$ on $J$ gives a constant-size exact circuit, whereas $\G$ requires $\Theta(\log n)=\Theta(2^L)$ gates even at $5\%$ relative error. In fact, $\log$ is unnecessary: $S_n$ achieves this accuracy in $O(L)$ scalar operations using $\exp$ as its sole transcendental primitive. Whenever square roots are available, adding $\exp$ alone to $\G$ removes the exponential separation.

\paragraph{Effect of the error floor.}
Under~\eqref{eq:relative_decompilation__meaning}, outputs below $\tau$ require only absolute error $\tau/20$, so the circuit may return zero whenever $T_L\le\tau/20$. \textit{How small can an auditor set $\tau$ before the surrogate costs more to run than the Transformer?}

\begin{corollary}[Output Range and Work]
\label{cor:floor-range}
In the setting of Theorem~\ref{thrm:BAD_SAAAD},
let $G_{L,\tau}$ denote the minimum cost of a $\G$-circuit
emulating $T_L$ to the accuracy prescribed by
\eqref{eq:relative_decompilation__meaning}.
Then, for $\tau=2^{-2^b}$ and a ``bit-exponent'' $b\ge0$,
\[
 \frac{G_{L,\tau}}{W_L}
 =\Theta\!\left(\frac{1+\min\{b,2^L\}}{L}\right).
\]
\end{corollary}

Increasing $b$ by one squares $\tau$. The circuit is cheaper than the Transformer for $b\ll L$, comparable at $b=\Theta(L)$, and exponential only once $b=\Theta(2^L)$ (Figure~\ref{fig:floor}).

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{Graphics/Floor_Cost.pdf}
\caption{Cost per token at the floor $\tau=2^{-2^b}$, for $k=r_\star=2$. Solid lines show explicit circuits for $L=9,\ldots,12$, and the dashed line shows our lower bound for $L=12$ (Appendix~\ref{app:floor-proof}). Floors in the shaded range can be represented in binary64.}
\label{fig:floor}
\end{figure}

\paragraph{Concrete crossover.}
Insist first on uniform relative error $\delta\df1/20$ everywhere, and write \[
e(g,f)\df\sup_{p\in J}|g(p)/f(p)-1|.
\]
Then, for $L\ge9$, put $q\df2^{L-2}$ and $n=2^q$. Repeated squaring computes $F_n(p)$ \emph{exactly} in $q$ squarings, doubling per added block and token. Since $e(S_n,F_n)\le\delta$ and $(1-\delta^2)/(1\pm\delta)=1\mp\delta$, rescaling by $1-\delta^2$ yields $e((1-\delta^2)F_n,S_n)\le\delta$.

\begin{figure*}[t]
\begin{minipage}[t]{.483\textwidth}
\centering
\includegraphics[width=\linewidth]{Graphics/Construction_Costs.pdf}
\caption{The Transformer budget $B_L$ first falls below the explicit circuit cost $C_L$ at $L=12$ ($11{,}748<12{,}361$).}
\label{fig:cost}
\end{minipage}\hfill
\begin{minipage}[t]{.483\textwidth}
\centering
\includegraphics[width=\linewidth]{Graphics/Surrogate_Errors.pdf}
\caption{Percentage of test points at which the relative error exceeds $\delta=1/20$. Bands show $\pm1$ sample standard deviation over ten fits.}
\label{fig:student}
\end{minipage}
\end{figure*}

For $k=r_\star=2$ and $\eta=1/2$, our Transformer budget $B_L$ and rescaled repeated-squaring cost $C_L$ satisfy
\[
 W_L\le B_L=L(84L-29),\qquad G_L\le C_L=1+L(q+6).
\]
$B_L$ first beats this explicit circuit at $L=12$ ($11{,}748<12{,}361$; Figure~\ref{fig:cost}), leaving open whether another circuit is cheaper there. By $L=14$, $T_{14}$ beats \emph{every} admissible $\G$-circuit (Appendix~\ref{app:costs}):
\[
 W_{14}\le B_{14}=16{,}058<18{,}029\le G_{14}.
\]
Yet for the same $T_{14}$ at the binary64 floor $\tau=2^{-1074}$, $25$ operations per token suffice (Appendix~\ref{app:floor-proof}), emulating $T_{14}$ in at most $14\cdot25=350$ operations, a $>51\times$ drop from changing the error criterion alone (Appendix~\ref{app:costs}).

\subsubsection{Why Is the Gap Exponential?}
\label{sec:proof}

Outputting zero always incurs $100\%$ relative error, however small $F_n(p)=(1-p)^n$ becomes. Studying $F_n$ suffices because $e(g,S_n),e(S_n,F_n)\le\delta$ implies
\[
 \frac{g}{F_n}=\frac{g}{S_n}\frac{S_n}{F_n}
 \in[(1-\delta)^2,(1+\delta)^2]
 \subset[\tfrac12,\tfrac32].
\]

\paragraph{Circuit lower bound.}
For one output, $s$ positive-cost gates depend on $O(s)$ predicate or selector bits. Fixing those bits enforces a low-degree polynomial relation at each gate, such as $(z-u)(z-v)=0$ for $z=\max(u,v)$. Eliminating intermediate values and multiplying over realizable bit patterns yields a nonzero polynomial $P$ of partial degree at most $D=2^{O(s)}$ with $P(p,g(p))=0$ on $J$. Tracking the decay of $F_n$ to $50\%$ relative accuracy requires $n\le240D^3\log(2D)$, forcing $s=\Omega(\log n)$.\footnote{See Lemmata~\ref{lem:overview_algebraic} and~\ref{lem:overview_variation}, as well as Figure~\ref{fig:lem-variation}.}

\paragraph{Swish upper bound.}
Write $v=-\log(1-p)$, so $F_n(p)=\e^{-nv}$. Replacing $v$ by $u$ scales the output by $\e^{n(v-u)}$, requiring $|u-v|=O(1/n)$ (roughly $\log_2 n$ bits). Starting from $u_0=0$, each block before the readout approximates one Newton step for $\e^{-u}=1-p$, namely $u_{j+1}=u_j+1-(1-p)\e^{u_j}$, roughly squaring the error per layer and reaching accuracy $O(1/n)$ in $O(\log\log n)$ blocks. For sufficiently negative $t$, $\sw(t)\approx t\e^t$, so taking $h=\log 2$ cancels the linear factor in $\sw(t)-2\sw(t-h)\approx h\e^t$. A small finite difference of $\e^{u+a(1-p)}$ at $a=0$ then approximates $(1-p)\e^u$, supplying the Newton update.\footnote{See Lemma~\ref{lem:overview_realization} and Figure~\ref{fig:lem-realization}.}

\paragraph{Direct sum across tokens.}
To rule out amortization via shared gates, we evaluate polynomials of total degree at most $D$ in the inputs and outputs on a grid (rows indexed by points, columns by polynomials). Inputs alone have rank at most $\binom{D+H}{H}$, and each positive-cost gate multiplies this bound by at most a constant $A$ (Lemma~\ref{lem:rank}). For large $n$, place $r=\lfloor\sqrt{n/32}\rfloor$ groups of $r$ points in each copy of $J$; output powers separate groups while Lagrange interpolation in the input separates points within each group. Forming tensor products across all $H$ tokens and comparing ranks at degree $D=2H(r-1)$ gives
\[
 (r^2/2)^H\le A^s\binom{D+H}{H}\le A^s(2\e r)^H,
\]
forcing $s=\Omega(H\log n)$ (Lemma~\ref{lem:rank-direct}). Setting $n=2^{2^{L-2}}$ yields an $L$-block stack; sharing it across $H=L$ tokens gives $P_L=20L-11$, $W_L=\Theta(L^2)$, and $G_L=\Theta(L2^L)$.

\section{Numerical Validation}
\label{sec:numerics}

\paragraph{Exact vs.\ binary64 precision.}
For $9\le L\le13$, we test $S_n$ against $F_n$ and $(1-\delta^2)F_n$ against $S_n$ on the $129$ points $p=i/256$ in $J$. In high precision, all $645$ pairs $(L,p)$ pass both $5\%$ checks. In binary64, however, $S_n$ fails on $128$ of the $129$ points even at $n=256$, where $F_n(p)\ge2^{-256}$ rules out target underflow (Appendix~\ref{sec:binary64}).

\paragraph{Why average error misleads fine-grained audits.}
We fit seven surrogate families (ReLU and Swish MLPs, KANs, polynomials, rational functions, cubic splines, and XGBoost) to $F_K(p)=(1-p)^K$ for $K=2^j$ ($j=1,\ldots,12$), matching the coefficient count of $S_K$ (Lemma~\ref{lem:overview_realization}) to within one (Figure~\ref{fig:student}; Appendix~\ref{app:student}). At $K=128$, fitted polynomials attain average test RMSE $6.47\times10^{-17}$, nearly nine orders of magnitude below the Transformer's $3.46\times10^{-8}$ (Figure~\ref{fig:rmse}), yet fail the $5\%$ relative test on $50.78\%$ of points on average while $S_{128}$ passes every one. Squared error weights relative error by $F_K(p)^2$, downweighting $p=1/2$ by $2^{-256}$ relative to $p=0$ (Figure~\ref{fig:pointwise}).

Still, failed fits do not imply circuit lower bounds. None of the $420$ fits for $K\ge128$ passes the full grid, even though repeated squaring computes $F_K$ \emph{exactly} at cost $j+5\le17$. At $K=256$, fitted polynomials miss $73.68\%$ of test points on average, whereas we certify a degree-$88$ polynomial with uniform relative error below $1.01\times10^{-4}$ on all of $J$ (Appendix~\ref{app:paired}). Proving a genuine decompilation barrier requires a theorem like Theorem~\ref{thrm:BAD_SAAAD}.

\section{Conclusion}
\label{sec:conclusion}

\textit{Are small Transformers always tractably interpretable by classical algorithms?} In the worst case, {\color{BADRESULT}no}: even compact $\Theta(L)$-parameter Transformers cannot be decoded into hybrid Boolean--semialgebraic circuits at $5\%$ uniform relative accuracy without $\Theta(L2^L)$ gates in exact real arithmetic (Theorem~\ref{thrm:BAD_SAAAD}), even with active attention (Theorem~\ref{thm:active-head}).

Yet the barrier disappears under practical audit floors. For the same Transformers $T_L$, our {\color{GOODRESULT}positive result} (Theorem~\ref{thrm:happpyyyy}) shows that enforcing $5\%$ relative accuracy down to outputs as small as $10^{-300}$ is exponentially cheaper than demanding it everywhere. In AI safety, the error criterion itself separates tractable \textit{broad-strokes} interpretations from intractable \textit{fine-grained} audits.

\section*{Impact Statement}
This paper studies theoretical limits and possibilities of algorithmically interpreting Transformers, with the goal of informing realistic specifications for AI safety audits. By clarifying how the chosen accuracy floor separates tractable broad-strokes interpretability from provably intractable fine-grained decompilation, our results may help researchers and practitioners design more principled verification targets. Because our theorems are worst-case bounds in exact real arithmetic, they should not be read as either ruling out practical interpretability tools or certifying the safety of any deployed model.

\section*{AI Disclosure Statement}
ChatGPT and Claude were jointly used to assist with the \texttt{Lean}~4 formalization, numerical experiments, and figure generation. Neon was used to polish the manuscript's language.

\bibliographystyle{icml2027}
\bibliography{refs}

\clearpage
\appendix
\onecolumn
\section{Proofs of the lemmas and the results in Section~\ref{s:main}}\label{app:lower}

Throughout Appendix~\ref{app:lower}, let $n\ge2$ be an integer and set
\[
 J=[0,1/2],\qquad F_n(p)=(1-p)^n,\qquad \delta=\frac1{20},\qquad
 m=\left\lceil\log_2\!\big(1+\log_2(100n)\big)\right\rceil.
\]
For $f>0$ on $J$, write $e(g,f)=\sup_{p\in J}|g(p)/f(p)-1|$. We use the gate types and costs in Table~\ref{tab:primitive-operations}. The arguments of each gate are ordered. At a real selector, $\operatorname{dom}(\operatorname{IF})=\{0,1\}\times\R^2$ and both data inputs satisfy~\eqref{eq:compatability}. A predicate may supply a numerical bit. Write $\deg 0=-\infty$ and $\prod_{i\in\varnothing}a_i=1$.

\paragraph{How the pieces fit together.}
Lemma~\ref{lem:overview_realization} builds the Transformer, and the second half of Lemma~\ref{lem:overview_decompilation} gives a circuit of matching cost. The lower bounds in Theorems~\ref{thrm:BAD_SAAAD}--\ref{thm:active-head} rest on Lemmas~\ref{lem:rank} and~\ref{lem:rank-direct} in Appendix~\ref{app:rank}. Lemmas~\ref{lem:overview_algebraic} and~\ref{lem:overview_variation} treat a single output by a more elementary route. The theorems do not depend on them, but they are a good place to see why circuits struggle with steep functions.

\begingroup
\paragraph{From the stack to a power.}
Take $k,r_\star,\eta$ as in Theorem~\ref{thrm:BAD_SAAAD} and use the notation of Section~\ref{s:main} for any $n\ge2$. Repeated squaring costs $O(\log n)$ gates, and we show that even $50\%$ relative error requires $\Omega(\log n)$ gates of cost one. In $O(\log\log n)$ blocks the Transformer uses Newton's method to approximate $-\log(1-p)$, multiplies by $-n$ and exponentiates with two Swish units.

Why does a lower bound for $F_n$ apply to $S_n$? If $e(g,S_n),e(S_n,F_n)\le\delta$, both factors in $g/F_n=(g/S_n)(S_n/F_n)$ lie in $[1-\delta,1+\delta]$. Thus $e(g,F_n)\le2\delta+\delta^2=41/400<1/2$.

\paragraph{Circuit degree.}
Given a $\G$-circuit computing $g$ on $J$ with $s$ positive-cost gates, we seek a nonzero polynomial $P$ with $P(p,g(p))=0$ throughout $J$. Lemma~\ref{lem:overview_algebraic} bounds its degree by an exponential in $s$. First set aside the predicates and selectors and write $z$ for a gate output. A binary product satisfies $z=u_1u_2$, a reciprocal satisfies $uz=1$, and a binary maximum satisfies $(z-u_1)(z-u_2)=0$ because $z$ equals one of the inputs. For $z=|u|$ we have $z^2=u^2$, and for even radicals $z^{2\ell}=u^2$. Each relation has total degree at most $B=\max\{2,k,2r_\star\}$. Eliminating the $s$ gate outputs one by one leaves a nonzero polynomial equation in $p$ and $g(p)$ of degree at most $2B^{2s}$ in each variable.

Even a discontinuous predicate returns just one bit. Since a projection uses only its selected input, every gate of cost one has at most $\kappa=\max\{k,3\}$ relevant inputs, including the control bit of each $\operatorname{IF}$. Record each relevant input that carries a predicate bit or controls a real selector, counting it only once. Including the output if it is a predicate bit gives at most $\kappa s+1$ bits. Fixing them turns selectors into projections and predicate values into constants. Multiply the resulting polynomials over all bit patterns that occur. At each $p$, at least one factor vanishes. In Figure~\ref{fig:lem-algebraic}, for example, the product is $(Y^9-X)(Y^3-X)(Y^3-X^2)(Y-X^2)$ with $X=p$ and $Y=g(p)$. Since degrees add under multiplication and there are at most $2^{\kappa s+1}$ factors, the degree in each variable is at most $
 2^{\kappa s+1}\cdot 2B^{2s}=4A^s$ and $ A=2^\kappa B^2$.

\begin{figure}[H]
\centering
\includegraphics[width=.54\linewidth]{Graphics/Overview_of_Proofli/fig_lemma_5_1_algebraic.pdf}
\caption{Lemma~\ref{lem:overview_algebraic} (circuit degree). (a)~For $r_\star\ge3$, the first bit selects $p$ or $\sqrt[3]{p}$. The second squares that value or takes its cube root. Purple marks the path $b_1b_2=01$. (b)~The four curves are $p^{1/9},p^{1/3},p^{2/3},p^2$ from top to bottom. The thick pieces trace $g(p)$, and the bar gives the two bits at each $p$.}
\label{fig:lem-algebraic}
\end{figure}
\endgroup

\begin{lemma}[Circuit degree]\label{lem:overview_algebraic}\label{lem:free}\label{lem:graph}
Set $\kappa=\max\{k,3\}$, $B=\max\{2,k,2r_\star\}$ and $A=2^\kappa B^2$. If a $\G$-circuit on $J$ computes $g$ with $s$ positive-cost gates, some $0\ne P\in\R[X,Y]$ satisfies, for all $p\in J$,
\[
 P(p,g(p))=0,\qquad
 \max\{\deg_X P,\deg_Y P\}\le4A^s.
\]
\end{lemma}
\begin{proof}[{Proof of Lemma~\ref{lem:overview_algebraic}}]
Fix a realization $(\Pi,\mathcal C)$, $\mathcal C=(V,E,(g_v)_{v\in V})$, of $g$ on $J$ with output vertex $o$. For $v\notin\Lin$ let $v_1,\ldots,v_{a_v}$ be the parents of $v$ in the argument order of $g_v$. Let $V_+$ be the set of positive-cost vertices and $V_0$ the set of predicates, meaning all zero-cost vertices outside $\Lin$. Then
\[
 V=\Lin\sqcup V_+\sqcup V_0,\qquad
 V_+=\{v^1,\ldots,v^s\}\ \text{(in topological order)},\qquad
 z_i(p)\df x^{(v^i)}(p),\qquad z\df(z_1,\ldots,z_s).
\]
As $d=1$, every row of $\Pi$ is $(1)$, so~\eqref{eq:base_variables} gives $x^{(v)}(p)=p$ for $v\in\Lin$.

\emph{Recorded bits.} For $v\in V_+$ put $I_v=\{j\}$ if $g_v$ projects onto argument $j$, and $I_v=\{1,\dots,a_v\}$ otherwise. Let $\star$ be a symbol distinct from all argument positions. Define
\[
\begin{aligned}
 \mathcal I_0&=\{(v,l):v\in V_+,\ l\in I_v,\ v_l\in V_0\},&
 \mathcal I_1&=\{(v,1):v\in V_+,\ g_v=\operatorname{IF}\},\\
 \mathcal I&=(\mathcal I_0\cup\mathcal I_1)\sqcup
 \begin{cases}\{\star\},&o\in V_0,\\ \varnothing,&o\notin V_0,\end{cases}&
 \beta_\iota(p)&=\begin{cases}x^{(v_l)}(p),&\iota=(v,l),\\ x^{(o)}(p),&\iota=\star.\end{cases}
\end{aligned}
\]
By~\eqref{eq:compatability}, $\beta:J\to\{0,1\}^{\mathcal I}$ even when a control is supplied by a positive-cost gate. Since $\mathcal I_0\cup\mathcal I_1\subseteq\bigcup_{v\in V_+}\{v\}\times I_v$,
\[
 \#\mathcal I\le1+\sum_{v\in V_+}\# I_v\le1+\kappa s,\quad
 U_\alpha=\beta^{-1}(\{\alpha\}),\quad J=\bigsqcup_{\alpha\in\beta(J)}U_\alpha,\quad
 \#\beta(J)\le 2^{\kappa s+1}.
\]

\emph{Relations on $U_\alpha$.} Fix $\alpha\in\beta(J)$ and let $X,Z_1,\ldots,Z_s$ be indeterminates. For $v=v^i$ and $l\in I_v$ put
\[
 u_{i,l}=\begin{cases}
 \alpha_{(v,l)},&(v,l)\in\mathcal I,\\
 X,&(v,l)\notin\mathcal I,\ v_l\in\Lin,\\
 Z_j,&(v,l)\notin\mathcal I,\ v_l=v^j\ (j<i),
 \end{cases}
 \qquad\text{so that}\qquad u_{i,l}(p,z(p))=x^{(v_l)}(p)\quad(p\in U_\alpha).
\]
By~\eqref{eq:computation_recursive}, unless $g_{v^i}$ is a reciprocal, $h_i(p,z(p))=0$ on $U_\alpha$ for the following $h_i=Z_i^{r_i}+\sum_{j<r_i}a_{ij}Z_i^j$ with $a_{ij}\in\R[X,Z_1,\ldots,Z_{i-1}]$.
\[
\begin{array}{llll}
\text{Gate at }v^i&h_i&r_i&\deg h_i\\ \hline
\text{Constant }c& Z_i-c&1&1\\
\text{Projection onto argument }l& Z_i-u_{i,l}&1&1\\
\text{Sum, product or power }f& Z_i-f((u_{i,l})_{l\in I_v})&1&\le\max\{1,k,r_\star\}\\
\operatorname{IF}&Z_i-u_{i,3-\alpha_{(v^i,1)}}&1&1\\
\max\{u_{i,1},\ldots,u_{i,a_v}\}&\prod_{l=1}^{a_v}(Z_i-u_{i,l})&a_v\le k&a_v\\
|u_{i,1}|& Z_i^2-u_{i,1}^2&2&2\\
\sqrt[\ell]{u_{i,1}}\quad(\ell\text{ odd})&Z_i^\ell-u_{i,1}&\ell\le r_\star&\ell\\
\sqrt[\ell]{|u_{i,1}|}\quad(\ell\text{ even})&Z_i^{2\ell}-u_{i,1}^2&2\ell\le2r_\star&2\ell
\end{array}
\]
Here $\deg$ is the total degree. In every row $1\le r_i\le B$ and $\deg a_{ij}+j\le\deg h_i\le B$ whenever $a_{ij}\ne0$.

\emph{Elimination.} For $0\le i\le s$ set $D_0=2B^{2s}$ and $M_i=2D_0 B^{s-i}$. Put
\[
 W=\begin{cases}
 X,&o\in\Lin,\\
 Z_j,&o=v^j,\\
 \alpha_\star,&o\in V_0,
 \end{cases}
 \qquad W(p,z(p))=g(p)\quad(p\in U_\alpha),\qquad
 R^{(s)}_{ab}=X^aW^b,\quad c_s\equiv1\quad(0\le a,b\le D_0).
\]
For $i=s,\ldots,1$ we define $R^{(i-1)}_{ab}$ and $c_{i-1}:U_\alpha\to\R\setminus\{0\}$ so that, for $0\le i\le s$ and all $a,b$,
\begin{equation}\label{eq:overview-elim}
 R^{(i)}_{ab}(p,z(p))=c_i(p)\,p^ag(p)^b\quad(p\in U_\alpha),\qquad
 \deg R^{(i)}_{ab}\le M_i,\qquad
 \deg_{Z_j}R^{(i)}_{ab}<B\quad(j>i).
\end{equation}
At $i=s$, $\deg(X^a W^b)\le a+b\le M_s$. At a nonreciprocal gate, divide by the monic $h_i$ in $Z_i$ over $\R[X,(Z_j)_{j\ne i}]$,
\[
 R^{(i)}_{ab}=Q_{abi}h_i+R^{(i-1)}_{ab},\qquad c_{i-1}=c_i,\qquad
 R^{(i-1)}_{ab}(p,z(p))=R^{(i)}_{ab}(p,z(p))\quad(p\in U_\alpha).
\]
For $e\ge r_i$ and $A$ independent of $Z_i$, each monomial reduction satisfies
\[
 AZ_i^e\longmapsto-\sum_{j<r_i}Aa_{ij}Z_i^{e-r_i+j},\qquad
 e-r_i+j\le e-1,\qquad
 \deg\big(Aa_{ij}Z_i^{e-r_i+j}\big)\le\deg(AZ_i^e)+B-r_i .
\]
Since $e\le M_i$, a term undergoes at most $M_i$ steps, so $\deg_{Z_i}R^{(i-1)}_{ab}<r_i\le B$ and $\deg R^{(i-1)}_{ab}\le M_i+M_i(B-r_i)\le BM_i=M_{i-1}$. If $z_i=1/u$ with $u=u_{i,1}$, then $u(p,z(p))\ne0$ on $U_\alpha$ by~\eqref{eq:compatability}. Write $R^{(i)}_{ab}=\sum_{j=0}^{M_i}A_{abj}Z_i^j$ with $A_{abj}\in\R[X,(Z_l)_{l\ne i}]$ and $\deg A_{abj}\le M_i-j$, and put
\[
 R^{(i-1)}_{ab}=\sum_{j=0}^{M_i}A_{abj}u^{M_i-j},\qquad
 c_{i-1}(p)=c_i(p)\,u(p,z(p))^{M_i}\ne0,\qquad
 \deg R^{(i-1)}_{ab}\le\max_j2(M_i-j)\le BM_i=M_{i-1},
\]
for which $R^{(i-1)}_{ab}(p,z(p))=u(p,z(p))^{M_i}R^{(i)}_{ab}(p,z(p))$ and $\deg_{Z_i}R^{(i-1)}_{ab}\le0$. As $a_{ij},u\in\R[X,Z_1,\ldots,Z_{i-1}]$, neither case raises $\deg_{Z_j}$ for $j>i$. This proves~\eqref{eq:overview-elim}. At $i=0$ (for $s=0$ this is the start), since $B^s\le D_0$,
\[
 R^{(0)}_{ab}\in\mathcal S\df\operatorname{span}\Big\{X^e\prod_{i=1}^sZ_i^{b_i}:0\le e\le2D_0B^s,\ 0\le b_i<B\Big\},\quad\
 \dim\mathcal S=(2D_0 B^s+1)B^s=D_0^2+B^s<(D_0+1)^2 .
\]
So the $(D_0+1)^2$ polynomials $R^{(0)}_{ab}$ satisfy $\sum_{a,b}\lambda_{ab}R^{(0)}_{ab}=0$ with some $\lambda\ne0$. For $Q_\alpha\df\sum_{a,b}\lambda_{ab}X^aY^b\ne0$ and $p\in U_\alpha$,
\[
 0=\sum_{a,b}\lambda_{ab}R^{(0)}_{ab}(p,z(p))=c_0(p)\,Q_\alpha(p,g(p)),\qquad\text{hence}\qquad Q_\alpha(p,g(p))=0 .
\]
Finally, $P\df\prod_{\alpha\in\beta(J)}Q_\alpha\ne0$ since $\R[X,Y]$ is an integral domain, $P(p,g(p))=0$ for $p\in J$ since $p\in U_{\beta(p)}$, and
\[
 \max\{\deg_XP,\deg_YP\}\le\#\beta(J)\,D_0\le2^{\kappa s+1}\cdot2B^{2s}=4(2^\kappa B^2)^s .
\]
Without predicates or selectors, $\mathcal I=\varnothing$ and $\#\beta(J)=1$, which gives $D_0=2B^{2s}$.
\end{proof}

\begingroup
\paragraph{Logarithmic variation.}
To bound $n$ in terms of $D$, suppose $0\ne P\in\R[X,Y]$ has degree at most $D$ in each variable, $P(p,g(p))=0$ on $J$, and $e(g,F_n)\le 1/2$. On $J$, $\log F_n(p)=n\log(1-p)$ has derivative $-n/(1-p)\le -n$, so between any $u<t$ it drops by at least $n(t-u)$. Because $g/F_n\in[1/2,3/2]$, $\log g$ must drop by the same amount up to at most $\log 3$. We can therefore bound $n$ by finding two separated points where $\log g$ changes by a controlled amount.

Expand $P(p,g(p))=\sum_{j=0}^D q_j(p)g(p)^j=0$, where $\deg q_j\le D$. At any $p$ where some $q_j(p)\ne0$, rank the terms by absolute value. The largest must be cancelled by at most $D$ others, each at most as large in magnitude as the runner-up. If these two are $q_i(p)g(p)^i$ and $q_j(p)g(p)^j$, then, as $g(p)>0$,
\[
 1\le\left|\frac{q_i(p)}{q_j(p)}\right|g(p)^{i-j}\le D.
\]
Taking logarithms gives
\[
 0\le\log\left|\frac{q_i(p)}{q_j(p)}\right|+(i-j)\log g(p)\le\log D.
\]
Suppose the same ordered pair $(i,j)$ occurs at $u$ and $t$. The two middle expressions then differ by at most $\log D$. Since $|i-j|\ge1$, the change in $\log g$ is bounded by $\log D$ plus the absolute changes in $\log|q_i|$ and $\log|q_j|$.

How can we bound the changes in the coefficients? Take $N+1$ equally spaced points on $J$ with $N=2(D+1)^2$. For each nonzero $q_j$, discard at most $D$ points, including a nearest grid point to each root $r$ of $q_j$, real or complex. Every remaining point $u$ is at least half a grid spacing from $r$, so $|u-r|\ge 1/(4N)$. For any two remaining points $u,t$,
\[
 \frac{|t-r|}{|u-r|}\le 1+\frac{|t-u|}{|u-r|}\le 1+2N.
\]
When we factor $q_j$ into linear factors, the leading coefficient cancels in the ratio $q_j(t)/q_j(u)$. Multiplying over at most $D$ roots and interchanging $u,t$ gives
\[
 \left|\log\left|q_j(u)/q_j(t)\right|\right|\le D\log(1+2N).
\]
At most $D(D+1)$ points are dropped, leaving more than $(D+1)^2$ points for at most $(D+1)^2$ pairs $(i,j)$. By the pigeonhole principle, two remaining points $u<t$ share the same pair (Figure~\ref{fig:lem-variation}(b)). Since $t-u\ge 1/(2N)$,
\[
 \begin{aligned}
 \frac{n}{2N}&\le\log\frac{F_n(u)}{F_n(t)}\le\log 3+\left|\log\frac{g(u)}{g(t)}\right|\\
 &\le\log 3+\log D+2D\log(1+2N).
 \end{aligned}
\]
With $N=2(D+1)^2$, this forces $n\le 240D^3\log(2D)$ (Lemma~\ref{lem:overview_variation}). Setting $D=4A^s$ and using $\log(2D)\le 2D$ gives $n\le 480D^4=122880A^{4s}$, so $s=\Omega(\log n)$.

\begin{figure}[H]
\centering
\includegraphics[width=.54\linewidth]{Graphics/Overview_of_Proofli/fig_lemma_5_2_variation.pdf}
\caption{Lemma~\ref{lem:overview_variation} (logarithmic variation). (a)~For the illustrated fits of degree two in each variable, $g/F_n-1$ stays in the grey $50\%$ band for $n=24$ and leaves it near $p=1/4$ for $n=60$. (b)~For $n=24$, crosses mark discarded points. The two largest terms have indices $(2,1)$ at filled points and $(0,1)$ at open points. Between $u=1/18$ and $t=1/4$, $\log g$ changes by at most $\log 2+4\log 37<15.14$. The drop in $\log F_n$ is $n\log(34/27)$, about $5.53$ for $n=24$ and $23.05$ for $n=100$. Since $23.05>15.14+\log 3$, this $g$ cannot fit $F_{100}$ within $50\%$.}
\label{fig:lem-variation}
\end{figure}
\endgroup

\begin{lemma}[Logarithmic variation]\label{lem:overview_variation}\label{lem:variation}
Suppose $0\ne P\in\R[X,Y]$ has partial degrees at most $D\in\mathbb N_+$ and $P(p,g(p))=0$ on $J$. Then
\[
 e(g,F_n)\le1/2\quad\Longrightarrow\quad n\le240D^3\log(2D).
\]
\end{lemma}
\begin{proof}[{Proof of Lemma~\ref{lem:overview_variation}}]
Let $0<a<1$, $g:[0,a]\to\R$ and $0\ne P\in\R[X,Y]$ with $\max\{\deg_X P,\deg_Y P\}\le D$. Assume $P(p,g(p))=0$ and $|g(p)/(1-p)^n-1|\le1/2$ for every $p\in[0,a]$. For $t\in[0,1]$ put $f(t)=(1-at)^n$, $y(t)=g(at)$ and $Q(X,Y)=P(aX,Y)$. Then $Q\ne0$ since $P(X,Y)=Q(X/a,Y)$, its partial degrees are at most $D$, and
\[
 Q(t,y(t))=0,\qquad
 0<\tfrac12f(t)\le y(t)\le\tfrac32f(t),\qquad
 |\log y(t)-\log f(t)|\le\log2\le1 .
\]
For $0\le u<t\le1$,
\begin{equation}\label{eq:overview-log-decay}
 \log f(u)-\log f(t)=na\int_u^t\frac{\dd v}{1-av}\ge na(t-u).
\end{equation}

\emph{Control of polynomial coefficients at grid points.} Put $N=2(D+1)^2$ and $\mathcal T=\{i/N:0\le i\le N,\ i\in\mathbb Z\}$. For every $d\in\mathbb N_0$, $S\subseteq\mathcal T$ and $0\ne q\in\R[X]$ with $\deg q\le d$ there is $A\subseteq S$ with $\#A\le d$ and
\begin{equation}\label{eq:overview-grid}
 q(x)\ne0,\qquad |q(z)|\le(1+2N)^d|q(x)|\qquad(x\in S\setminus A,\ z\in S).
\end{equation}
We induct on $d$. If $S=\varnothing$ or $q$ is constant, in particular if $d=0$, take $A=\varnothing$. Otherwise choose $x_0\in S$ with $|q(x_0)|=\min_S|q|$ and put
\[
 r(X)=\frac{q(X)-q(x_0)}{X-x_0}\in\R[X]\setminus\{0\},\qquad \deg r\le d-1,\qquad A=A'\cup\{x_0\},
\]
where $A'$ is the set obtained for $r$, $S\setminus\{x_0\}$ and $d-1$. Then $\#A\le d$. Let $x\in S\setminus A$ and $z\in S\setminus\{x_0\}$. Since $r(x)\ne0$, $|x-x_0|\ge1/N$, $|z-x_0|\le1$ and $|q(x_0)|\le|q(x)|$,
\[
\begin{aligned}
 0<|r(x)|&\le N\big(|q(x)|+|q(x_0)|\big)\le2N|q(x)|,\\
 |q(z)|&\le |q(x_0)|+|z-x_0||r(z)|\le|q(x)|+(1+2N)^{d-1}|r(x)|\\
 &\le \big(1+2N(1+2N)^{d-1}\big)|q(x)|
 \le (1+2N)^d|q(x)|,
\end{aligned}
\]
and for $z=x_0$ the bound is $|q(x_0)|\le|q(x)|$.

\emph{Two points with the same dominant terms.} Write $Q(X,Y)=\sum_{j=0}^D q_j(X)Y^j$ and $\mathcal J=\{j:q_j\ne0\}\ne\varnothing$. For $j\in\mathcal J$ let $A_j$ be the set in~\eqref{eq:overview-grid} for $q_j$, $\mathcal T$ and $d=D$, and $S_0=\mathcal T\setminus\bigcup_{j\in\mathcal J}A_j$. Then
\[
 \#S_0\ge N+1-D(D+1)=(D+1)^2+D+2>(D+1)^2,
\]
and~\eqref{eq:overview-grid} in both orders gives, for $j\in\mathcal J$ and $t,u\in S_0$,
\begin{equation}\label{eq:coefficient-log}
 q_j(t)q_j(u)\ne0,\qquad
 \big|\log|q_j(t)|-\log|q_j(u)|\big|\le D\log(1+2N).
\end{equation}
For $t\in S_0$ put $w_b(t)=q_b(t)y(t)^b$, and let $i=i(t)$ and $j=j(t)$ be the indices of the largest and second largest $|w_b(t)|$, ties broken by the smaller index. Since $w_b(t)\ne0$ for $b\in\mathcal J$ and $\sum_{b=0}^Dw_b(t)=0$,
\[
 0<|w_i(t)|=\Big|\sum_{b\ne i}w_b(t)\Big|\le D|w_j(t)|,\qquad
 \Phi(t)\df\log\left|\frac{w_i(t)}{w_j(t)}\right|
 =\log\left|\frac{q_i(t)}{q_j(t)}\right|+(i-j)\log y(t)\in[0,\log D],
\]
and $i,j\in\mathcal J$. There are at most $(D+1)^2<\#S_0$ pairs $(i,j)$, so some $u<t$ in $S_0$ have the same pair, $i\ne j$. By~\eqref{eq:coefficient-log},
\[
\begin{aligned}
 |\log y(t)-\log y(u)|&\le|i-j|\,|\log y(t)-\log y(u)|\\
 &=\left|\Phi(t)-\Phi(u)-\log\left|\frac{q_i(t)}{q_i(u)}\right|+\log\left|\frac{q_j(t)}{q_j(u)}\right|\right|
 \le\log D+2D\log(1+2N).
\end{aligned}
\]
As $t-u\ge1/N$ and $|\log y-\log f|\le1$ at $u$ and at $t$, \eqref{eq:overview-log-decay} yields
\[
 \frac{na}{N}\le \log f(u)-\log f(t)\le2+\log D+2D\log(1+2N).
\]
Now $N\le8D^2$, $1+2N\le17D^2\le(2D)^5$ and $\log 2=\int_1^2 v^{-1}\,\dd v\ge1/2$, so $2\le4D\log(2D)$, $\log D\le D\log(2D)$ and
\[
 na\le8D^2(4+1+10)D\log(2D)=120D^3\log(2D).
\]
For $a=1/2$ this is $n\le240D^3\log(2D)$.
\end{proof}

\newpage

\begingroup
\paragraph{Why $O(\log\log n)$ blocks suffice.}
Let $v=-\log(1-p)$, so $F_n(p)=\e^{-nv}$. Because $v$ is multiplied by $n$ in the exponent, an accuracy of $1/(100n)$ in $v$, or about $\log_2(100n)$ binary digits, keeps the final relative error well under $5\%$. Since $v$ solves $\e^{-u}=1-p$, we start Newton's method at $u_0=0$ (Figure~\ref{fig:lem-realization}(a)). The update and error bound are
\[
 \begin{gathered}
 u_{j+1}=u_j+1-(1-p)\e^{u_j},\\
 0\le v-u_{j+1}\le\tfrac12(v-u_j)^2\le 2^{1-2^{j+1}}.
 \end{gathered}
\]
Each step roughly squares the error, doubling the number of correct digits. At $p=1/2$, the errors of $u_1,\dots,u_4$ are about $0.2$, $0.02$, $0.0002$ and $10^{-8}$. Hence $m=\lceil\log_2(1+\log_2(100n))\rceil=O(\log\log n)$ steps give $n|v-u_m|\le 1/100$.

With attention disabled, each of the first $m$ blocks approximates one Newton step by adding the increment $1-(1-p)\e^{u_j}$ up to a small error. To produce the exponential, we combine two Swish units (Figure~\ref{fig:lem-realization}(b)). For very negative $w$, $\sw(w)=w/(1+\e^{-w})\approx w\e^w$. Taking $h=\log 2$ gives $2\e^{w-h}=\e^w$, so $\sw(w)-2\sw(w-h)\approx w\e^w-(w-h)\e^w=h\e^w$, cancelling the factor $w$. Putting $w=z-b$ for a large $b$ and scaling by $\e^b/h$ yields
\[
 E_b(z)=\frac{\e^b}{h}\big(\sw(z-b)-2\sw(z-b-h)\big)\approx\e^z,
\]
which satisfies $|\e^{-z}E_b(z)-1|\le\tau^2$ on $z\le 3$ for $b=6\log(100n)$ and $\tau=(100n)^{-2}$.

Since $\e^u$ is its own derivative, we can approximate the product $(1-p)\e^u$ by a finite difference. For small $\tau$, the difference quotient $(\e^{u+\tau a}-\e^u)/\tau$ is close to $a\e^u$. Taking $a=1-p$ and using two copies of $E_b$ gives the following approximation with four Swish units.
\[
 (1-p)\e^u\approx\frac{E_b(\bar u+\tau(1-\bar p))-E_b(\bar u)}{\tau}.
\]
Here $(\bar p,\bar u)$ are the coordinates recovered after $\LN_\eta$ and rescaling. Storing $(p,u)$ in a zero-mean vector of scale $\sqrt\eta\,\tau$ lets $\eta$ dominate the normalization denominator, so $(\bar p,\bar u)=(p,u)+O(\tau^2)$ for $|u|\le 1$. Let $u_*$ be the value recovered after the $m$ approximate updates and the final normalization. The total error satisfies $n|u_*-v|<3/200$ by~\eqref{eq:stack-final}. Two final Swish units give $S_n(p)=E_b(-nu_*)\approx F_n(p)$.

This builds a one-token Transformer $S_n$ with $m+1$ blocks and $e(S_n,F_n)\le\delta$. Sharing these weights across $H$ tokens gives $S_{n,H}(x)=(S_n(x_i))_{i=1}^H$ of size $20m+9$ and work between $H(m+1)$ and $H(84m+55)$ (Lemma~\ref{lem:overview_realization}).

\begin{figure}[H]
\centering
\includegraphics[width=.54\linewidth]{Graphics/Overview_of_Proofli/fig_lemma_5_3_realization.pdf}
\caption{Lemma~\ref{lem:overview_realization} (Transformer realization). The first $m$ blocks approximate Newton steps and the last approximates the exponential. (a)~At $p=1/2$, the tangents to $\e^{-u}$ meet the dashed line at $u_1$ and $u_2$. Bar lengths show the correct bits, measured by $-\log_2|v-u_j|$ for $j=1,\ldots,4$. (b)~After division by $\e^b$, the two Swish terms (purple and blue) sum to $\e^{-b}E_b(z)$ (green), which approaches $\e^{z-b}$ (dashed) in relative error as $z-b\to-\infty$.}
\label{fig:lem-realization}
\end{figure}
\endgroup

\begin{lemma}[Transformer realization]\label{lem:overview_realization}
For $n\ge2$ and $\eta>0$, there exists a one-token Transformer $S_n:J\to(0,\infty)$ with $m+1$ blocks, embedding dimension six, zero attention and at most four Swish units per block satisfying $e(S_n,F_n)\le\delta$. Sharing all maps across $H\ge1$ tokens gives $S_{n,H}(x)=(S_n(x_i))_{i=1}^H$ with
\[
 \begin{aligned}
 \operatorname{Size}(S_{n,H})&=20m+9,\\
 H(m+1)\le\operatorname{Work}(S_{n,H})&\le H(84m+55).
 \end{aligned}
\]
\end{lemma}

\noindent\emph{Remark.} Setting all attention parameters to zero in~\eqref{eq:block} gives a valid Transformer under Definition~\ref{def:t}, with the attention sublayer and its residual connection acting together as the identity $Y^{(j)}=X^{(j)}$. We make this choice deliberately because the Swish branch alone suffices for the lower bound in Theorem~\ref{thrm:BAD_SAAAD}.

\begin{proof}[{Proof of Lemma~\ref{lem:overview_realization}}]
Let $n\ge2$, $\eta>0$, $p\in J$ and $v=-\log(1-p)\in[0,\log2]$, so $F_n(p)=\e^{-nv}$. Put
\[
 C_n=100n,\quad m=\left\lceil\log_2(1+\log_2 C_n)\right\rceil,\quad
 \tau=C_n^{-2},\quad \gamma=\sqrt\eta\,\tau,\quad b=6\log C_n,\quad h=\log2.
\]
These do not depend on $p$, and $C_n\ge200$, $0<\tau\le 200^{-2}$. The exponential series gives
\[
 \e\le\frac52+\frac16\sum_{j\ge0}4^{-j}=\frac{49}{18}<\frac{11}{4},\quad
 \e^3<21,\quad
 \frac12\le\int_1^2\frac{\dd x}{x}=h<\frac45
 \quad\left(\e^{4/5}\ge1+\frac45+\frac8{25}>2\right).
\]
By convexity of the exponential and $\sum_{j\ge0}t^j/j!\le\sum_{j\ge0}t^j$ for $0\le t<1$, we have
\begin{equation}\label{eq:elementary-estimates}
 0\le1-\frac{1}{\sqrt{1+x}}
 =\frac{x}{\sqrt{1+x}(1+\sqrt{1+x})}\le\frac{x}{2}\ \ (x\ge0),
 \qquad
 1+t\le\e^t\ \ (t\in\R),
 \qquad
 \e^t\le\frac{1}{1-t}\ \ (0\le t<1).
\end{equation}

\emph{Newton iteration.} The Newton map for $\e^{-u}-(1-p)$ is
\[
 G_p(u)=u-\frac{\e^{-u}-(1-p)}{-\e^{-u}}=u+1-(1-p)\e^u=u+1-\e^{u-v}.
\]
Let $u_0=0$, $u_{j+1}=G_p(u_j)$ and $d_j=v-u_j$. Then $0\le d_0=v<1$, and if $d_j\ge0$,
\[
 0\le d_{j+1}=d_j-1+\e^{-d_j}=\int_0^{d_j}(1-\e^{-s})\,\dd s
 \le\min\Big\{d_j,\int_0^{d_j}s\,\dd s\Big\}=\min\{d_j,d_j^2/2\}.
\]
By induction $0\le u_j\le v$ and $d_j\le2^{1-2^j}$, since $(2^{1-2^j})^2/2=2^{1-2^{j+1}}$. Since $2^m\ge1+\log_2 C_n$ and $1+\log_2 C_n\le8+n\le4^n$ ($10\le4^2$ and $9+n\le4(8+n)$),
\begin{equation}\label{eq:newton-depth}
 d_m\le2^{1-2^m}\le C_n^{-1},\qquad
 m\le2n .
\end{equation}

\emph{Two Swish units.} For $z\in\R$ let $w=z-b$ and $a=\e^w$, and put
\[
 E_b(z)=\frac{\e^b}{h}\big(\sw(z-b)-2\sw(z-b-h)\big)
 =\frac{\e^b}{h}\left(\frac{wa}{1+a}-\frac{(w-h)a}{1+a/2}\right).
\]
Since $\e^{b-z}a=1$,
\[
 \e^{-z}E_b(z)-1
 =\frac{1+a-wa/(2h)}{(1+a)(1+a/2)}-1
 =-\frac a2\cdot\frac{1+a+w/h}{(1+a)(1+a/2)} .
\]
If $z\le3$, then $w\le3-b<0$, $a\le1$, $2h\ge1$ and $\frac{\dd}{\dd w}\big((1-w)\e^w\big)=-w\e^w\ge0$, so
\begin{equation}\label{eq:two-swish}
 |\e^{-z}E_b(z)-1|\le\frac a2\Big(2+\frac{|w|}h\Big)\le(1-w)\e^w\le(b-2)\e^{3-b}
 \le6C_n\cdot21\cdot C_n^{-6}\le C_n^{-4}=\tau^2 .
\end{equation}

\emph{One update.} In~\eqref{eq:block} let $d_{\mathrm{key}}=d_{\mathrm{out}}=1$ and take the zero maps $Q^{(j)},K^{(j)},V^{(j)}:\R^6\to\R$ and $O^{(j)}:\R\to\R^6$. For $H\ge1$, $0\le j\le m$ and $1\le i\le H$,
\[
 s_{il}=0\ (1\le l\le H),\qquad [Z^{(j)}]_i=\frac{\sum_{l=1}^H\e^0\,0}{\sum_{l=1}^H\e^0}=\frac0H=0,\qquad Y^{(j)}=X^{(j)}.
\]
 Let $e_1,\ldots,e_6$ be the standard basis of $\R^6$ and, reading rows as columns,
\[
 E(p)=X(0),\qquad X(u)=\gamma(p,-p,u,-u,0,0)^\top,\qquad
 (\bar p,\bar u)=\frac{(p,u)}{\sqrt{1+\tau^2(p^2+u^2)/3}} .
\]
$X(u)$ has mean $0$ and variance $\gamma^2(p^2+u^2)/3=\eta\tau^2(p^2+u^2)/3$, so $\LN_\eta X(u)=\tau(\bar p,-\bar p,\bar u,-\bar u,0,0)^\top$. For $|u|\le1$, by~\eqref{eq:elementary-estimates},
\begin{equation}\label{eq:stack-scale}
 0\le\bar p\le p,\qquad |\bar u|\le|u|,\qquad
 |\bar p-p|+|\bar u-u|\le(p+|u|)\frac{\tau^2(p^2+u^2)}{6}\le\tau^2 .
\end{equation}
For $0\le j<m$ take, with $\mathbf1_a$ the column of $a$ ones,
\[
\begin{aligned}
 A^{(j)}&=\tau^{-1}\mathbf1_4 e_3^\top-(1,1,0,0)^\top e_1^\top,
 & b^{(j)}&=(\tau-b,\tau-b-h,-b,-b-h)^\top,\\
 B^{(j)}&=-\frac{\gamma\e^b}{h\tau}(e_3-e_4)(1,-2,-1,2),
 & c^{(j)}&=\gamma(e_3-e_4).
\end{aligned}
\]
With $z=\bar u+\tau(1-\bar p)$ and $r=\sw\bullet(A^{(j)}\LN_\eta X(u)+b^{(j)})$,
\[
\begin{aligned}
 A^{(j)}\LN_\eta X(u)+b^{(j)}
   &=(z-b,z-b-h,\bar u-b,\bar u-b-h)^\top,\\
 B^{(j)}r+c^{(j)}
   &=\gamma(e_3-e_4)\left(1-\frac{\e^b}{h\tau}(r_1-2r_2-r_3+2r_4)\right)
   =\gamma(e_3-e_4)\left(1-\frac{E_b(z)-E_b(\bar u)}{\tau}\right),
\end{aligned}
\]
so the block maps $X(u)$ to $X(\widehat G_p(u))$, where
\[
 \widehat G_p(u)=u+1-
 \frac{E_b(\bar u+\tau(1-\bar p))-E_b(\bar u)}{\tau}.
\]

\emph{Error in one update.} Let $|u|\le1$ and $a=1-\bar p\in[1/2,1]$, so $\bar u+\tau a\le2$. Then
\[
 G_p(u)-\widehat G_p(u)
 =\frac{E_b(\bar u+\tau a)-E_b(\bar u)}{\tau}-(1-p)\e^u,
\]
and by~\eqref{eq:two-swish}, Taylor's formula and~\eqref{eq:stack-scale},
\[
\begin{aligned}
 \frac{|E_b(\bar u+\tau a)-\e^{\bar u+\tau a}|+|E_b(\bar u)-\e^{\bar u}|}{\tau}
 &\le \frac{2\tau^2\e^2}{\tau}=2\e^2\tau,\\
 0\le \frac{\e^{\bar u+\tau a}-\e^{\bar u}}{\tau}-a\e^{\bar u}
 &=\frac1\tau\int_0^{\tau a}(\tau a-s)\e^{\bar u+s}\,\dd s
 \le\frac{(\tau a)^2\e^2}{2\tau}\le\frac{\e^2\tau}2,\\
 |a\e^{\bar u}-(1-p)\e^u|
 &\le\e^{\bar u}|\bar p-p|+(1-p)|\e^{\bar u}-\e^u|
 \le\e\big(|\bar p-p|+|\bar u-u|\big)\le\e\tau^2 .
\end{aligned}
\]
Adding these,
\begin{equation}\label{eq:stack-local}
 |\widehat G_p(u)-G_p(u)|\le(5\e^2/2+\e\tau)\tau\le24\tau.
\end{equation}

\emph{Accumulated error.} For $u\in[-1/10,v+1/10]\subseteq[-1,1]$ we have $0<\e^{u-v}\le\e^{1/10}\le10/9$, so $|G'_p(u)|=|1-\e^{u-v}|\le1$. Let $\widehat u_0=0$ and $\widehat u_{j+1}=\widehat G_p(\widehat u_j)$. For $0\le j\le m$,
\begin{equation}\label{eq:stack-global}
 |\widehat u_j-u_j|\le24j\tau\le48n\tau=\frac{48}{10^4n}<\frac1{10} .
\end{equation}
This holds for $j=0$. If it holds for some $j<m$, then $\widehat u_j\in[-1/10,v+1/10]$ since $0\le u_j\le v$, and by~\eqref{eq:stack-local}
\[
 |\widehat u_{j+1}-u_{j+1}|
 \le|\widehat G_p(\widehat u_j)-G_p(\widehat u_j)|+\left|\int_{u_j}^{\widehat u_j}G'_p(s)\,\dd s\right|
 \le24\tau+24j\tau=24(j+1)\tau .
\]
Let $u_*$ be $\bar u$ at $u=\widehat u_m$. By~\eqref{eq:stack-scale}, \eqref{eq:stack-global} and~\eqref{eq:newton-depth},
\begin{equation}\label{eq:stack-final}
 n|u_*-v|\le n\big(|u_*-\widehat u_m|+|\widehat u_m-u_m|+d_m\big)
 \le n\tau^2+48n^2\tau+\frac n{C_n}
 \le10^{-8}+\frac{48}{10^4}+\frac1{100}<\frac3{200} .
\end{equation}

\emph{Final block.} The first $m$ blocks map $E(p)=X(\widehat u_0)$ to $X(\widehat u_m)$. Take
\[
 A^{(m)}=-n\tau^{-1}\mathbf1_2e_3^\top,\qquad b^{(m)}=(-b,-b-h)^\top,\qquad
 B^{(m)}=\frac{\gamma\e^b}{h}e_5(1,-2),\qquad c^{(m)}=0,\qquad R(x)=\gamma^{-1}e_5^\top x.
\]
The preactivations are $-nu_*-b$ and $-nu_*-b-h$, so block $m$ adds $\gamma E_b(-nu_*)e_5$ and $S_n(p)=E_b(-nu_*)$. As $-nu_*\le n|u_*-v|<3/200$, \eqref{eq:two-swish}, \eqref{eq:stack-final} and~\eqref{eq:elementary-estimates} give
\[
 \frac{19}{20}
 <(1-\tau^2)\Big(1-\frac3{200}\Big)
 \le \frac{S_n(p)}{F_n(p)}
 =\big(\e^{nu_*}E_b(-nu_*)\big)\e^{n(v-u_*)}
 \le\frac{1+\tau^2}{1-3/200}<\frac{21}{20}.
\]

\emph{Size.} For $x\in J^H$, $W\in\R^{H\times6}$ and $1\le i\le H$, take $[E_H(x)]_i=E(x_i)$ and $(R_H(W))_i=R([W]_i)$. The update identity and the vanishing attention branch give inductively
\[
 [X^{(j)}]_i=\left.X(\widehat u_j)\right|_{p=x_i}\quad(0\le j\le m),\qquad
 (S_{n,H}(x))_i=R([X^{(m+1)}]_i)=S_n(x_i).
\]
The entries are shared across rows and counted separately across blocks. Since $b>\tau>0$ and $h>0$,
\[
 \operatorname{Size}(S_{n,H})
 =\underbrace{2}_{E}
 +m\big(\underbrace{6}_{A^{(j)}}+\underbrace{4}_{b^{(j)}}+\underbrace{8}_{B^{(j)}}+\underbrace{2}_{c^{(j)}}\big)
 +\underbrace{2}_{A^{(m)}}+\underbrace{2}_{b^{(m)}}+\underbrace{2}_{B^{(m)}}+\underbrace{1}_{R}
 =20m+9 .
\]
Every coefficient has modulus at most
\[
 \max\Big\{\frac n\tau,\ b+h+\tau,\ \frac{2\gamma\e^b}{h\tau},\ \gamma,\ \frac1\gamma\Big\}
 \le(8+4\sqrt\eta+1/\sqrt\eta)\,(100n)^6 .
\]

\emph{Nonvanishing of the residual updates.} The last increment is $\gamma S_n(p)e_5\ne0$. For $j<m$ set $D_j(p)=\widehat u_{j+1}(p)-\widehat u_j(p)$. Since $1+\e^{-t}>0$ and $1+\tau^2(p^2+u^2)/3\ge1$, the recursion extends to $p\in\R$ with $\widehat u_j,D_j$ real analytic. Put $K=\max_{|t|\le3/\tau}|E_b(t)|$. For $p,u\in\R$,
\[
 \max\{|\bar p|,|\bar u|\}\le\frac{\sqrt3}{\tau},\qquad
 |\bar u+\tau(1-\bar p)|\le\frac{\sqrt3}{\tau}+\tau+\sqrt3\le\frac3\tau,\qquad
 |\widehat u_j(p)|\le\sum_{i<j}|D_i(p)|\le j(1+2K/\tau).
\]
For $p>0$, $u=\widehat u_j(p)$ and fixed $j$,
\[
 (\bar p,\bar u)=
 \frac{(1,u/p)}{\sqrt{p^{-2}+\tau^2(1+(u/p)^2)/3}}
 \xrightarrow[p\to+\infty]{}(\sqrt3/\tau,0).
\]
Since $\tau-\sqrt3<-1$, estimate~\eqref{eq:two-swish} yields
\[
 E_b(\tau-\sqrt3)\le(1+\tau^2)\e^{-1}<1-\tau^2\le E_b(0),\qquad
 \lim_{p\to+\infty} D_j(p)=1+\frac{E_b(0)-E_b(\tau-\sqrt3)}{\tau}>1 .
\]
If $D_j|_J\equiv0$, then $Z=\bigcap_{r\ge0}\{p\in\R:D_j^{(r)}(p)=0\}$ is closed and contains $(0,1/2)$. For $a\in Z$ there exists $r_a>0$ such that
\[
 D_j(p)=\sum_{l\ge0}\frac{D_j^{(l)}(a)}{l!}(p-a)^l=0
 \qquad (|p-a|<r_a).
\]
Differentiating on $(a-r_a,a+r_a)$ gives $(a-r_a,a+r_a)\subseteq Z$. Hence $Z$ is open, so $Z=\R$, contradicting the limit. Each of the $H(m+1)$ row updates therefore contributes at least one scalar operation.

\emph{Scalar work.} In the row-wise evaluation, compute the six centered entries once and share the inverse normalization factor. One $\LN_\eta$ uses
\[
 \underbrace{1}_{1/6}+\underbrace{5+1}_{\text{mean}}+\underbrace{6}_{x^\circ}+\underbrace{6}_{(x_i^\circ)^2}+\underbrace{5+1}_{\|x^\circ\|_2^2/6}+\underbrace{3}_{+\eta,\ \sqrt{\cdot},\ (\cdot)^{-1}}+\underbrace{6}_{\text{scaling}}=34
\]
operations. The map $\sw(t)=t\,(1+\exp(0-t))^{-1}$ uses $5$. An affine coordinate with $a\ge1$ nonzero weights and $b_0\in\{0,1\}$ nonzero biases uses $a+(a+b_0-1)$ operations. The resulting count is
\[
\begin{aligned}
 \operatorname{Work}(S_{n,H})
 \le H\Big[\underbrace{2}_{E}
 &+m\big(\underbrace{34}_{\LN_\eta}+\underbrace{4+4+2+2}_{A^{(j)},\,b^{(j)}}+\underbrace{4\cdot5}_{\sw}+\underbrace{8+8}_{B^{(j)},\,c^{(j)}}+\underbrace{2}_{\text{residual}}\big)\\
 &+\big(\underbrace{34}_{\LN_\eta}+\underbrace{2+2}_{A^{(m)},\,b^{(m)}}+\underbrace{2\cdot5}_{\sw}+\underbrace{3}_{B^{(m)}}+\underbrace{1}_{\text{residual}}\big)+\underbrace{1}_{R}\Big]
 =H(84m+55).
\end{aligned}
\]
Finally, $\log_2 n\le1+\log_2C_n\le9\log_2 n$ gives $\log_2\log_2 n\le m\le1+\log_2(9\log_2 n)$, so $m=\Theta(\log\log n)$.
\end{proof}

\begingroup
\paragraph{Putting the two bounds together.}
Write $G(n,H)$ for the minimum $\G$-cost at relative error $\delta$ for $S_{n,H}$ on $J^H$. Setting every input to $p$ and keeping only the gates that feed the first output gives $G(n,H)\ge G(n,1)$. For the upper bound we apply scaled repeated squaring to each row (Figure~\ref{fig:lem-decompilation}). The two bounds yield $G(n,1)=\Theta(\log n)$ in Lemma~\ref{lem:overview_decompilation}.

\begin{figure}[H]
\centering
\includegraphics[width=.54\linewidth]{Graphics/Overview_of_Proofli/fig_lemma_5_4_decompilation.pdf}
\caption{Lemma~\ref{lem:overview_decompilation}. (a)~On the diagonal, retaining the ancestors of the first output gives $d'_0+s'\le d_0+s$. (b)~Reading $13=(1101)_2$ from left to right gives the exponents $1,3,6,13$ before scaling by $399/400$. Each gold cell adds one to the exponent.}
\label{fig:lem-decompilation}
\end{figure}
\endgroup

\begin{lemma}[Direct decompilation]\label{lem:overview_decompilation}
For integers $n\ge2$, $H\ge1$ put $G(n,H)=\operatorname{Work}^{\G:(H)}_{\mathrm{rel}}(S_{n,H},J^H,\delta)$. Then
\[
 G(n,1)\le G(n,H)\le H(7+3\lfloor\log_2 n\rfloor),
\]
and $G(n,1)=\Theta(\log n)$. The lower bound holds for positive-cost gates alone, uniformly in $H$.
\end{lemma}
\begin{proof}[{Proof of Lemma~\ref{lem:overview_decompilation}}]
Let $\delta=1/20$, $B=\max\{2,k,2r_\star\}$, $\kappa=\max\{k,3\}$ and $A=2^\kappa B^2>1$.

\emph{Lower bound.} Let $(\Pi,\mathcal C)$ have $s$ positive-cost gates and output $g:J\to\R$ with $\|g/S_n-1\|_{\infty,J}\le\delta$. By Lemma~\ref{lem:overview_realization}, $S_n>0$ and $1-\delta\le S_n/F_n\le1+\delta$, so on $J$
\[
 1-\frac{39}{400}=(1-\delta)^2\le
 \frac{g}{F_n}=\frac{g}{S_n}\cdot\frac{S_n}{F_n}
 \le(1+\delta)^2=1+\frac{41}{400},
 \qquad\text{hence}\qquad
 \|g/F_n-1\|_{\infty,J}\le\frac{41}{400}<\frac12 .
\]
Lemma~\ref{lem:overview_algebraic} gives $0\ne P\in\R[X,Y]$ of partial degrees at most $D=4A^s$ with $P(p,g(p))=0$ on $J$. By Lemma~\ref{lem:overview_variation} and $\log(2D)\le2D$,
\[
 n\le240D^3\log(2D)\le480D^4=122880\, A^{4s}.
\]
Taking logarithms and using~\eqref{eq:wired-cost},
\begin{equation}\label{eq:overview-paid}
 G(\Pi,\mathcal C)=d_0+s\ge s\ge\frac{\log n-\log122880}{4\log A}
 \ \ \Big({}\ge\frac{\log n}{8\log A}\ \text{ if }\ n\ge122880^2\Big).
\end{equation}

\emph{Restriction to one output.} Let $(\Pi,\mathcal C)$, $\mathcal C=(V,E,(g_v)_{v\in V})$, have relative error at most $\delta$ for $S_{n,H}$ on $J^H$, and let $o$ be its first output. Put
\[
 V'=\{o\}\cup\{v\in V:\text{there is a directed path from }v\text{ to }o\},\qquad
 d'_0=\#(\Lin\cap V'),\qquad \Pi'=\mathbf1_{d'_0\times1},
\]
and let $\mathcal C'$ be the restriction of $\mathcal C$ to $V'$. If $v\in V'$ then $\pa(v)\subseteq V'$, so gates and parent lists are unchanged, the sources of $\mathcal C'$ are $\Lin\cap V'$, and $d_0'\ge1$ since $V'$ is finite and acyclic. Every $v\in V'\setminus\{o\}$ has a successor in $V'$, so $o$ is the only sink and $\mathcal C'$ is connected. For $p\in J$, \eqref{eq:base_variables} gives $\Pi(p\mathbf1_H)=p\mathbf1_{d_0}$, so by~\eqref{eq:computation_recursive}, in topological order,
\[
 x^{(v)}_{\mathcal C'}(p)=x^{(v)}_{\mathcal C}(p\mathbf1_H)\quad(v\in V'),
\]
and~\eqref{eq:compatability} holds for $\mathcal C'$ on $J$. At $v=o$ this yields
\[
 \left|\frac{\Rep_{\Pi'}[\mathcal C'](p)}{S_n(p)}-1\right|
 =\left|\frac{(\Rep_\Pi[\mathcal C](p\mathbf1_H))_1}{(S_{n,H}(p\mathbf1_H))_1}-1\right|\le\delta,
 \qquad G(\Pi',\mathcal C')=d'_0+s_{\mathcal C'}\le d_0+s_{\mathcal C}=G(\Pi,\mathcal C).
\]
So~\eqref{eq:overview-paid} bounds $s_{\mathcal C}\ge s_{\mathcal C'}$ from below for every $H$, and minimizing over $(\Pi,\mathcal C)$ gives the first inequality of the lemma once the minimum exists.

\emph{Upper bound.} Let $c=1-\delta^2=399/400$. By Lemma~\ref{lem:overview_realization}, on $J$
\[
 1-\delta=\frac{1-\delta^2}{1+\delta}
 \le\frac{cF_n}{S_n}
 \le\frac{1-\delta^2}{1-\delta}=1+\delta ,
\]
so it suffices to compute $(cF_n(p_i))_{i=1}^H$ exactly. Let $q=\lfloor\log_2 n\rfloor$ and let $b_1,\ldots,b_q\in\{0,1\}$ be the binary digits of $n$ after the leading one, that is,
\[
 n=2^q+\sum_{j=1}^q b_j2^{q-j},\qquad
 a_0=1,\quad a_j=2a_{j-1}+b_j=2^j+\sum_{r=1}^j b_r2^{j-r},\qquad a_q=n .
\]
Use $\Pi=I_H$. For $1\le i\le H$ and $1\le j\le q$, construct the following vertices, with $y_{i,0}=x_i$.
\[
\begin{array}{lll}
 \text{Value}&\text{Operations}&\text{Cost}\\ \hline
 x_i=1+(-1)\cdot p_i &\text{two unary constants, one product, one sum}&4\\
 y'_{i,j-1}=y_{i,j-1},\quad z_{i,j}=y'_{i,j-1}y_{i,j-1}&\text{one projection, one product}&2\\
 y_{i,j}=\begin{cases}z_{i,j},&b_j=0,\\ z_{i,j}x_i,&b_j=1\end{cases}
 &\text{reuse }z_{i,j}\text{ or append one product}&b_j
\end{array}
\]
The constant $-1$ reads $p_i$ and $1$ reads $(-1)p_i$. The new projection gives distinct parents for the square. Since $z_{i,j}$ is a new vertex, the optional product also has distinct parents. Inductively,
\[
 y_{i,0}=x_i^{a_0},\qquad y_{i,j-1}=x_i^{a_{j-1}}\ \Longrightarrow\
 y_{i,j}=x_i^{2a_{j-1}+b_j}=x_i^{a_j},\qquad y_{i,q}=x_i^n .
\]
Let $V_*$ consist of all vertices constructed so far, including the sources. Append, in order, a free predicate $t$, a unary constant $v_c$ and the $H$ products $o_i$,
\[
 \begin{array}{lll}
 \pa(t)=V_*,& x^{(t)}\equiv0,&\text{cost }0,\\
 \pa(v_c)=\{t\},& x^{(v_c)}\equiv c,&\text{cost }1,\\
 \pa(o_i)=\{v_c,\text{vertex for }y_{i,q}\},&
 x^{(o_i)}=cy_{i,q}=cF_n(p_i),&\text{cost }1\text{ per }i.
 \end{array}
\]
All edges point forward in creation order. Every $v\in V_*$ satisfies $v\to t\to v_c\to o_i$ for every $i$. Thus the graph is weakly connected, with precisely $H$ sources and $H$ sinks. Every positive-cost gate has arity at most two and full domain. Therefore
\[
 G(\Pi,\mathcal C)=H+H\left(4+2q+\sum_{j=1}^{q}b_j\right)+1+H
 \le H(6+3q)+1\le H(7+3q).
\]
Both minima in the lemma thus exist, as minima of nonempty sets of integers $\ge0$. With $H=1$ and~\eqref{eq:overview-paid},
\[
 \frac{\log n}{8\log A}\le\operatorname{Work}^{\mathbb{G}}_{\rm{rel}}(S_n,J,\delta)\le7+3\log_2 n
 \qquad(n\ge122880^2),
\]
which is the asserted $\Theta(\log n)$.
\end{proof}

\subsection{The cost of sharing gates across outputs}\label{app:rank}
A circuit may use the same gate for several outputs, so the one-output bound of Lemma~\ref{lem:overview_decompilation} does not simply add up over the $H$ tokens. We need a quantity that does. Following \citet{smolensky1996} and \citet{sudan2012powers}, we count dimensions. Run the circuit on many inputs, evaluate polynomials of degree at most $D$ in its inputs and outputs, and write the values in a matrix with one row per input. A circuit with few gates can only produce a matrix of low rank, because every gate value solves an equation of low degree and raises the rank by at most a constant factor (Lemma~\ref{lem:rank}). A circuit that follows the Transformer on every token must produce a matrix of high rank, because its outputs run through many different scales (Lemma~\ref{lem:rank-direct}). Comparing the two ranks gives the bound. The constant factor per gate is
\[
 A=\begin{cases}
 3 & k=\rad=2,\\
 \max\{k+1,2\rad\} & \text{otherwise}.
 \end{cases}
\]

\begin{lemma}[Evaluation rank]\label{lem:rank}
Let a $\G$-circuit on $J^H$ have $s$ positive-cost gates. Fix all but $h$ of its inputs, which leaves a free variable $x\in J^h$, and select $h$ of its outputs, collected in $y$. Take finitely many points $x$ at which all selected outputs are positive, and evaluate any finite list of polynomials in $(x,y)$ of total degree at most $D$ at these points. The matrix of values, with one row per point and one column per polynomial, has rank at most
\begin{equation}\label{eq:upperrank}
 A^s\binom{D+h}{h}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{One equation per gate.}
Let $Z_1,\ldots,Z_s$ be the values of the positive-cost gates in topological order. A gate reads earlier gate values, the free inputs $x$, constants (the frozen inputs are among them) and free bits. For each gate we write down one polynomial equation $F_i(x,Z_1,\ldots,Z_i)=0$ that holds at all our points, whatever values the free bits take there. We need two properties. The total degree $d_i$ of $F_i$ is at most $A$, and $F_i$ remains a nonzero polynomial in $Z_i$ after the actual values of the earlier gates are inserted. For now let $A=\max\{k+1,2\rad\}$. The sharper constant for $k=\rad=2$ comes at the end.

Write $z=Z_i$ and let $u_j$ be the real arguments of the gate. If $a\ge1$ further arguments are free bits, we use the polynomials below. A bit is either zero or one, so each of them vanishes for every choice of the bits.
\[
\begin{array}{ll}
 \text{Sum}&\prod_{l=0}^a(z-\sum_j u_j-l)\\[2pt]
 \text{Product}& z(z-\prod_j u_j)\\[2pt]
 \text{Maximum}& z(z-1)\prod_j(z-u_j)\\[2pt]
 \text{Real selector, one free data bit}&z(z-1)(z-u)\\[2pt]
 \text{Real selector, two free data bits}&z(z-1)
\end{array}
\]
Empty products equal one. If all arguments are real, a sum, product, constant, projection or power $f$ gives $z-f$, a maximum gives $\prod_j(z-u_j)$, and a selector gives $(z-u)(z-v)$, whatever its control says. An absolute value gives $z^2-u^2$, an odd radical $z^\ell-u$, an even radical $z^{2\ell}-u^2$, and a reciprocal $uz-1$ with $u\ne0$. A projection reads only its chosen argument, and a constant ignores its argument. Projections and unary operations applied to a bit return a bit, which gives $z(z-1)$.

The outputs need no equations of their own. Each of them is a gate value, an input, a constant or a free bit. A free bit that serves as an output equals one at our points, because the outputs there are positive.

\emph{Making the leading coefficients scalar.}
We want to use these equations to replace high powers of $Z_i$ by lower ones without raising the total degree. This works if the coefficient of $Z_i^{d_i}$ is a nonzero number. For a reciprocal it can be zero, since $uz-1$ has degree two but is linear in $z$. A small perturbation repairs this. For $\epsilon>0$ we replace $F_i=0$ by $F_i+\epsilon Z_i^{d_i}=0$. The coefficient of $Z_i^{d_i}$ in $F_i$ is a number because $F_i$ has total degree $d_i$. After the perturbation it is a nonzero number for all sufficiently small $\epsilon$.

The perturbed equations still have solutions near the true gate values. At every point we choose complex solutions one gate after the other, so that they converge to the true values as $\epsilon\to0$. This is possible because the roots of a polynomial depend continuously on its coefficients. To see this, let polynomials $P_\epsilon$ of degree at most $d$ converge coefficientwise to $P\ne0$ with $P(z_0)=0$. If no roots approached $z_0$, then along a subsequence all roots would keep a distance of at least some $c>0$ from $z_0$. Factoring over $\mathbb C$ would give
\[
 |P_\epsilon(w)|\le|P_\epsilon(z_0)|(1+|w-z_0|/c)^d\longrightarrow0
\]
for every $w$, which contradicts $P\ne0$. The complex values are only inserted into polynomials. We never evaluate a predicate at them.

\emph{Counting monomials.}
Now go through $Z_s,\ldots,Z_1$ and use the perturbed equation of each gate to remove all powers of $Z_i$ with exponent $d_i$ or higher. The coefficient of $Z_i^j$ in $F_i$ has total degree at most $d_i-j$, so the total degree never goes up. Since $F_i$ involves only $x$ and $Z_1,\ldots,Z_i$, the powers of later gates that we have already reduced do not come back. In the end every polynomial of degree at most $D$ in $(x,y)$ is a combination of the monomials
\[
 x^\alpha\prod_{i=1}^s Z_i^{a_i},\qquad |\alpha|\le D,\quad 0\le a_i<d_i,
 \qquad \#\text{family}=\binom{D+h}{h}\prod_i d_i.
\]
The coefficients of this combination are the same for every row. The perturbed matrix therefore has rank at most the size of the family, which means that all its larger minors are zero. As $\epsilon\to0$, the same minors of the original matrix are zero as well. This proves~\eqref{eq:upperrank} with the general constant.

\emph{Why $A=3$ suffices for $k=\rad=2$.}
With binary gates and square roots, every equation above has degree at most three except $z^4-u^2=0$ for $z=\sqrt{|u|}$. If we knew the sign of $u$, the equation $z^2=\pm u$ would do. Splitting our points by this sign at every square root would cost a factor of two each time, so we split only where the sign is really unknown.

\emph{Step 1, routing.} Let $s_{\rm sel}$ be the number of real selectors and binary maxima. Split the points according to which argument each of these gates returns. This gives at most $2^{s_{\rm sel}}$ parts. On each part such a gate only copies one of its arguments, which may be a bit, and we substitute that argument for it. Projections, unary maxima, and powers and radicals of order one are copies too, and we substitute them in the same way. Every remaining gate is counted at most once below.

\emph{Step 2, signs.} On a fixed part let $s_{\rm rad}$ be the number of remaining square roots, and let $s_\pm$ be the number of other remaining gates whose sign we do not know in advance. Constants have a fixed sign. Inputs, bits, absolute values, squares, square roots and sums of two bits are nonnegative. A gate of unknown sign is therefore a sum with a real argument, a product or a reciprocal, and its equation has degree at most two. A square root only needs the sign of its own argument. Let $t$ be the number of distinct arguments of square roots whose sign is unknown, so $t\le\min\{s_{\rm rad},s_\pm\}$. Split the points once more by the signs of these $t$ arguments, and count zero as nonnegative. On each resulting part a square root satisfies $z^2-u=0$ or $z^2+u=0$, or $z(z-1)=0$ if its argument is a bit.

\emph{Step 3, adding up.} On each part we apply the counting argument above, and then we add the ranks of the parts. Leaving out the common binomial coefficient, one routing part contributes at most
\[
 2^{t+s_{\rm rad}+s_\pm}\,3^{s-s_{\rm sel}-s_{\rm rad}-s_\pm}
 \le (2^{3/2})^{s_{\rm rad}+s_\pm}\,3^{s-s_{\rm sel}-s_{\rm rad}-s_\pm}\le 3^{s-s_{\rm sel}},
\]
because $t\le(s_{\rm rad}+s_\pm)/2$ and $2^{3/2}<3$. There are at most $2^{s_{\rm sel}}$ routing parts, so the total is at most $3^s$.
\end{proof}

The factor $A^s$ in~\eqref{eq:upperrank} appears only once, however many outputs we select. If we bounded each output by its own polynomial relation and multiplied the $h$ bounds, this factor would appear $h$ times, and we would gain nothing from the additional outputs.

\begin{lemma}[Success on a subset of outputs]\label{lem:rank-direct}
Let $f_i:J\to(0,\infty)$ satisfy
\begin{equation}\label{eq:decay}
 \log f_i(u)-\log f_i(t)\ge b(t-u)\qquad(0\le u<t\le1/2)
\end{equation}
for all $i=1,\ldots,H$. Let $g=(g_i)$ be the output of a single $\G$-circuit with $s$ positive-cost gates. Call coordinate $i$ successful at $x$ if
\begin{equation}\label{eq:pass}
 \tfrac14 f_i(x_i)\le g_i(x)\le4f_i(x_i).
\end{equation}
Any stricter test may be used in its place. For an integer $r\ge2$ satisfying $32r^2\le b$, put $p_r=4\e/r$. If $x$ is uniform on $J^H$, then every nonempty set $S$ of outputs satisfies
\begin{equation}\label{eq:subset}
 \boxed{\quad\Prob(\text{all coordinates in }S\text{ pass})\le A^s p_r^{|S|},\quad}
\end{equation}
where $A$ is the constant from Lemma~\ref{lem:rank}. For $N$ the number of passing coordinates and $\bar\rho=\E[N]/H$, it follows that
\begin{equation}\label{eq:mean}
 s\log A\ \ge\ H\left(\bar\rho\log(1+1/p_r)-\log 2\right).
\end{equation}
If the success events are not measurable, both bounds hold for any measurable subsets of them. A circuit that succeeds at every input satisfies $1\le A^sp_r^H$ without any measurability assumption.
\end{lemma}

In words, each additional output multiplies the chance of success by $p_r$, and each additional gate wins back at most a factor of $A$.

\begin{proof}
We choose test points at which the outputs must take very different sizes, show that the resulting matrix is close to the identity, and compare its rank with Lemma~\ref{lem:rank}.

\emph{A grid with well-separated output scales.}
Fix a set $S$ of $h\ge1$ outputs. We start with a single coordinate and write $f$ for its reference function. Put $\sigma=1/(4r^2)$ and choose a parity $\omega\in\{0,1\}$ and a shift $\nu\in[0,1]$. These two only matter at the end, when we average over many grids. The grid consists of $r$ groups of $r$ nodes each,
\[
 x_{j,l}=\tfrac12-\sigma(2rj+r\omega+l+\nu),\qquad 0\le j,l<r.
\]
Groups run from right to left, and neighboring groups are $(r+1)\sigma$ apart. For $1\le j<r$ let $\xi_j$ be the midpoint of the gap between groups $j-1$ and $j$. Every node is at least $1/(8r)$ away from each of these midpoints. By~\eqref{eq:decay}, the values of $f$ at a node and at a midpoint therefore differ by a factor of at least $\e^{b/(8r)}\ge\e^{4r}$.

\emph{The size of the output reveals the group.}
Set $\lambda_0=1$ and $\lambda_j=\lambda_{j-1}/f(\xi_j)$. Let $y$ be a successful value at a node $x=x_{j,l}$. We claim that $\lambda_jy^j$ is by far the largest of the numbers $\lambda_0,\lambda_1y,\ldots,\lambda_{r-1}y^{r-1}$. Passing from $j$ to another index $k$ multiplies it by $|k-j|$ factors. For $k>j$ these are $y/f(\xi_i)$ with $j<i\le k$, and for $k<j$ they are $f(\xi_i)/y$ with $k<i\le j$. By~\eqref{eq:decay} and~\eqref{eq:pass}, each factor is at most $4\e^{-b/(8r)}$. With $d=|k-j|\ge1$ this gives
\begin{equation}\label{eq:weight}
 \frac{\lambda_k y^k}{\lambda_j y^j}\le (4\e^{-b/(8r)})^d\le(4\e^{-4r})^d.
\end{equation}

\emph{Interpolation reveals the node.}
Inside a group we use Lagrange interpolation in $x$. Write $L_{k,m}(x)=\prod_{l\ne m}(x-x_{k,l})/(x_{k,m}-x_{k,l})$ for the Lagrange cardinal polynomial of node $m$ in group $k$. It equals one at this node and zero at the other nodes of its group. At nodes of other groups it can be large, but not large enough to beat~\eqref{eq:weight}. Indeed, for $k\ne j$ the distance from $x=x_{j,l}$ to any node in group $k$ is at most $(2d+1)r\sigma$, so
\begin{align*}
 \sum_{m=0}^{r-1}|L_{k,m}(x)|
 &\le\sum_{m=0}^{r-1}\frac{[(2d+1)r]^{r-1}}{m!\,(r-1-m)!}
 =\frac{[2(2d+1)r]^{r-1}}{(r-1)!}\\
 &\le[4\e(2d+1)]^{r-1}\le \exp(4d(r-1)).
\end{align*}
Here $(r-1)!\ge((r-1)/\e)^{r-1}$ and $4\e(2d+1)\le\e^{4d}$ for $d\ge1$.

Now evaluate the $r^2$ functions $\lambda_ky^kL_{k,m}(x)$, one for each node, at $x=x_{j,l}$ and divide them by $\lambda_jy^j$. Within group $j$ we get one for the node itself and zero for all others. By~\eqref{eq:weight}, the absolute values from all other groups add up to at most
\[
 2\sum_{d\ge1}(4\e^{-4})^d<1.
\]
The squared Euclidean norm of the complete normalized row is therefore at most two.

\emph{Several outputs at once.}
Return to the $h$ outputs in $S$. Choose a grid for every input coordinate and freeze the inputs outside $S$ at grid nodes. The other $h$ coordinates range over a product grid with $r^{2h}$ nodes. Let $\mathcal P$ be the set of those nodes at which all $h$ outputs succeed. If $\mathcal P$ is empty there is nothing to prove.

Form a matrix with one row for each node in $\mathcal P$. Its columns are products over $i\in S$ of one function from the one-coordinate construction, evaluated at $(x_i,g_i(x))$. As polynomials in the inputs and outputs they have total degree at most $D=2h(r-1)$. Divide each row by the product of its $h$ normalizing factors $\lambda_jy^j$, and keep only the columns that belong to nodes in $\mathcal P$, in the same order as the rows. Call the resulting square matrix $V$.

An output may depend on all inputs, but this does no harm. For a fixed row, the entries before we drop columns form a tensor product of $h$ vectors, each of squared norm at most two. Hence
\[
 \operatorname{tr}V=|\mathcal P|,\qquad \|V\|_F^2\le 2^h |\mathcal P|.
\]
A matrix with a large trace and a small norm must have large rank. The trace is at most the sum of the singular values, which is at most $\sqrt{\rank V}\,\|V\|_F$, so $\rank V\ge|\mathcal P|/2^h$. Scaling rows and dropping columns never increases the rank, so Lemma~\ref{lem:rank} gives
\[
 \frac{|\mathcal P|}{2^h}\le\rank V\le A^s\binom{(2r-1)h}{h}
 \le A^s(2\e r)^h.
\]
Dividing by the number $r^{2h}$ of nodes, we see that at most a fraction $A^s(4\e/r)^h$ of them can succeed. This holds for every choice of the frozen inputs, hence also on average over them.

\emph{From grids to uniform inputs.}
For each coordinate independently, choose $\omega$ uniformly in $\{0,1\}$, $\nu$ uniformly in $[0,1]$, and one node uniformly from the grid. The integer $2rj+r\omega+l$ is then uniform on $\{0,\ldots,2r^2-1\}$, and adding $\nu$ spreads the point uniformly over the corresponding cell. The chosen point is thus uniform on $J$, and the $H$ coordinates together are uniform on $J^H$. Averaging the grid bound proves~\eqref{eq:subset} for measurable success events.

With arbitrary predicates the success event need not be measurable. The grid bound holds for any set of successful nodes, so the same averaging applies to every measurable subset of the event and bounds its inner probability. If the circuit succeeds at every input, then all nodes of a single grid succeed and no averaging is needed.

\emph{From joint to average success.}
It remains to deduce~\eqref{eq:mean}. Let $I_i$ indicate success of coordinate $i$, let $t\ge0$, and expand the product below. By~\eqref{eq:subset}, the term of a nonempty subset $S$ has expectation at most $A^s(tp_r)^{|S|}$. The empty subset contributes $1\le A^s$. Together with Jensen's inequality this gives
\[
 (1+t)^{H\bar\rho}\le\E(1+t)^N
 =\E\prod_i(1+t I_i)\le A^s(1+tp_r)^H .
\]
Take $t=1/p_r$ and logarithms to obtain~\eqref{eq:mean}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thrm:BAD_SAAAD}]
We compare everything with the power $f_i=F_n$, whose logarithm falls at rate $-(\log F_n)'=n/(1-p)\ge n$. If $g_i$ passes the $5\%$ test against $S_n$ at some input, then
\[
 \frac{g_i}{F_n}=\frac{g_i}{S_n}\frac{S_n}{F_n}
 \in[(19/20)^2,(21/20)^2]\subset[1/4,4],
\]
so coordinate $i$ succeeds there in the sense of~\eqref{eq:pass}. For large $n$ we can therefore apply Lemma~\ref{lem:rank-direct} with $b=n$ and $r=\lfloor\sqrt{n/32}\rfloor$. If every coordinate passes, then $s\ge H\log(r/(4\e))/\log A$. More generally, suppose that a uniform input and a uniformly chosen coordinate pass with probability at least $\rho_0>0$. Then~\eqref{eq:mean} yields
\[
 s\ge\frac{H}{\log A}\big[\rho_0\log(1+r/(4\e))-\log2\big]=\Omega_{\rho_0,k,\rad}(H\log n).
\]
For arbitrary predicates the pass probability is an inner probability, that is, the supremum over measurable subsets of the pass event. There are only $H$ coordinates, so we can choose such a subset for each of them separately. Taking the supremum gives the same inequality.

For small $n$ it is enough to show $s\ge H$ in the uniform case. At the input $(1/2,\ldots,1/2)$ every passing output lies strictly between zero and $1/2$, so neither an input nor a bit can supply it. The $H$ distinct sinks are therefore paid gates. The upper bound $H(7+3\lfloor\log_2 n\rfloor)$ follows from Lemma~\ref{lem:overview_decompilation}. For $(F_n(x_i))_{i=1}^H$ the same circuit works with final scaling constant one.

Fix $L\ge9$ and $H\ge1$. Set $q=2^{L-2}$, $n=2^q$, $T_{L,H}=S_{n,H}$ and $T_L=T_{L,L}$. Then
\[
\begin{aligned}
 2^{L-2}&<1+\log_2(100n)\\
 &=2^{L-2}+1+\log_2 100<2^{L-1},\\
 m&=\lceil\log_2(1+\log_2(100n))\rceil=L-1.
\end{aligned}
\]
By Lemma~\ref{lem:overview_realization},
\[
\begin{aligned}
 P_L&=\operatorname{Size}(T_{L,H})=20L-11,\\
 HL&\le\operatorname{Work}(T_{L,H})\le H(84L-29).
\end{aligned}
\]
Thus $G(n,H)=\Theta(H2^L)$, uniformly in $H$. Taking $H=L$ gives $G_L=\Theta(L2^L)$. Since $P_L=\Theta(L)$ and $W_L=\Theta(L^2)$, for a constant $c=c(k,\rad)>0$ we obtain
\begin{equation}\label{eq:two-gains}
 c\,2^L\le\frac{G_L}{P_L}\le 2^L,\qquad
 c\,\frac{2^L}{L}\le\frac{G_L}{W_L}\le\frac{2^L}{L}.
\end{equation}
Here $7+3q\le2^L$ for $L\ge9$. For $D_L\in\{P_L,W_L,\max\{P_L,W_L\}\}$, we also obtain
\[
 \lim_{L\to\infty}\frac{\log_2(G_L/D_L)}{L}=1,\qquad
 \lim_{L\to\infty}\frac{\log_2(G_L/D_L)}{P_L}=\frac1{20}.
\]
\end{proof}

\subsection{Approximation with a tolerance}\label{app:floor-proof}
\begin{proof}[Proof of Theorem~\ref{thrm:happpyyyy}]
We first note that the stack is a little more accurate than Lemma~\ref{lem:overview_realization} promises. By~\eqref{eq:stack-final} we have $n|u_*-v|<3/200$, and the relative error of the two Swish units is at most $(100n)^{-4}$. Hence
\[
 0.98\le (1-(100n)^{-4})(1-3/200)
 \le S_n/F_n\le (1+(100n)^{-4})/(1-3/200)\le1.02 .
\]

\emph{Lower bound.} We zoom in on the part of each interval where $F_n$ is still above the floor. There the test is purely relative, up to constants, and Lemma~\ref{lem:rank-direct} applies. Let $\beta=\min\{n,\log(1/\tau)\}$ be positive and substitute $p=(\beta/n)t$ with $t\in J$ in every coordinate. Since $-\log(1-p)\le2p$ on $J$, we have $F_n(p)\ge\e^{-\beta}\ge\tau$, and $\log F_n$ still falls at rate at least $\beta$ as a function of $t$. A passing output satisfies
\[
 |g_i-F_n|\le|g_i-f|+|f-F_n|\le(1.02/20+0.02)F_n,
\]
which gives~\eqref{eq:pass} with $t\mapsto F_n((\beta/n)t)$ as reference function. The inputs of the circuit are now nonnegative linear functions of $t$, so the proof of Lemma~\ref{lem:rank} goes through unchanged. For large $\beta$ we take $r=\lfloor\sqrt{\beta/32}\rfloor$ in Lemma~\ref{lem:rank-direct} and obtain $s=\Omega(H\log\beta)$.

For all other $\beta$ it is enough to show $s\ge H$. Set every input equal to $1-2^{-1/n}\le1-2^{-1/2}<0.3$. Then $F_n=1/2$, and every passing output lies in $[0.44,0.56]$. Neither an input nor a bit can supply such a value, so the $H$ outputs come from $H$ different paid gates.

\emph{Upper bound.} Above the floor we need an accurate copy of $F_n$, and below it any tiny value will do. The function $(1+np/M)^{-M}$, with $M$ a power of two, stays close to $\e^{-np}$ and costs only $\log_2M$ squarings. We therefore want $M$ to be as small as the floor allows. Let $T=\log(100/\tau)$ and $M=2^{\lceil\log_2(100T^2)\rceil}$. If $n\le M$, we compute $F_n$ itself by repeated squaring, and the bounds on $S_n/F_n$ give $|F_n/f-1|\le1/0.98-1<1/20$. Otherwise put
\[
 x=np,\qquad g=R_M(x)=(1+x/M)^{-M}.
\]
We compare both $g$ and $F_n$ with $\e^{-x}$. For $x\ge0$, integrating $u/(1+u)\le u$ from $0$ to $x/M$ gives $0\le x+\log R_M(x)\le x^2/(2M)$. For $0\le p\le1/2$, integrating $u/(1-u)\le2u$ gives $0\le-\log F_n(p)-x\le x^2/n$. As long as $x\le T$, both errors are small,
\[
 0\le\log(g/F_n)\le x^2/(2M)+x^2/n\le 3/200,
\]
and $1/1.02\le g/f\le\exp(3/200)/0.98$ lies within the allowed band. Once $x\ge T$, both functions are negligible. Since $R_M$ is decreasing and $F_n\le\e^{-x}$, we have $g\le\exp(3/200)\tau/100$ and $f\le1.02\tau/100$, so $|g-f|<\tau/20$. One constant shared by all rows connects the circuit, and its cost is
\[
 O\big(H\log(2+\min\{n,M\})\big)=O\big(H\log(2+\min\{n,\log(1/\tau)\})\big),
\]
since $100T^2\le M<200T^2$. This proves~\eqref{eq:floor}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:floor-range}]
Put $q=2^{L-2}$, so that $n=2^q$, and note that $\log(1/\tau)=2^b\log2$. With $b'=\min\{q,b\}$, the smaller of these two numbers lies between $2^{b'}\log2$ and $2^{b'}$. Hence $\log(2+\min\{n,\log(1/\tau)\})=\Theta(1+b')$, uniformly in $L$ and $b$. Since $\frac14\min\{2^L,b\}\le b'\le\min\{2^L,b\}$, Theorem~\ref{thrm:happpyyyy} with $H=L$ gives $G_{L,\tau}=\Theta(L(1+\min\{b,2^L\}))$. Dividing by $W_L=\Theta(L^2)$ proves the claim.
\end{proof}

\paragraph{An explicit circuit at the binary64 floor.}
At a concrete floor the constants are small. Take $k=r_\star=2$, $\tau=2^{-1074}$, $n=2^{2^{L-2}}$ with $L\ge9$, $x=np$, $M=2^{16}$ and $t=x/M$. We use
\[
 g(p)=(1+t+t^2/2)^{-M}
     =\left(1+p\left(\frac{n}{M}+\frac{n^2}{2M^2}p\right)\right)^{-M}.
\]
The derivative of $t-\log(1+t+t^2/2)$ is $t^2/(2+2t+t^2)\in[0,t^2/2]$. For $x\le750$,
\[
 0\le\log(g/F_n)\le\frac{750^3}{6M^2}+\frac{750^2}{n}<0.017,
 \qquad \frac1{1.02}\le\frac{g}{S_n}\le\frac{\e^{0.017}}{0.98}<1.05.
\]
For $x\ge750$, both outputs are at most $1.02\e^{-750}<2^{-1074}/20$. Counting one input, three constants, two sums, two products, sixteen unary squares and a reciprocal gives at most $25$ per token. The constants are exact reals. The choice of floor specifies the accuracy criterion alone. The quadratic term costs three gates, but without it we would need $M=2^{24}$ and $30$ operations.

The same argument works at any floor. Put $T=\log(21/\tau)$ and let $M$ be the smallest power of two with $T^3/(6M^2)+T^2/n\le0.017$. This costs $9+\log_2M$ operations per token. If no such $M$ exists, or if repeated squaring is cheaper, we square instead. These are the solid curves in Figure~\ref{fig:floor}.

\paragraph{Free predicates and dynamic range.}
In the free-predicate model, the range of the output alone bounds the cost of any function. The idea is to round the output, let predicates return the bits of the rounded value, and multiply this value back together. For any $f:U\subseteq\R^d\to[m_0,M_0]$ with $m_0>0$, put $c=21/19$, $N=\max\{1,\lceil\log_c(M_0/m_0)\rceil\}$ and $j=\min\{N-1,\lfloor\log_c(f/m_0)\rfloor\}$. Since $1\le f/(m_0 c^j)\le c$, the value $(21/20)m_0c^j$ has relative error at most $1/20$. Free predicates can return all $\lceil\log_2 N\rceil$ bits of $j$. Each bit costs one constant $c^{2^i}$, one selector between that constant and one, and one product, so $d+2+3\lceil\log_2 N\rceil$ suffices. If $N=1$ one unary constant suffices. For positive finite binary64 values, $M_0/m_0<2^{2098}$ gives $\lceil\log_2N\rceil\le14$ and a cost of at most $d+44$, whatever $f$ is. The predicates do all the work here. This is a statement about the model and no recipe for an audit. The explicit arithmetic construction above also works when only paid comparisons are available.

\subsection{An active attention head}\label{app:active-head}

We now include the following variant of the main positive result; which does not need attention effectively switched off.
We simply include this to highlight that our result is not only about swish, but that it holds equally with an active softmax attention layer.  

\paragraph{Does attention have to be switched off?}
No. Put $H$ reference tokens in front of $H$ data tokens, which carry the inputs, and read off at each data token how much of its attention falls on the reference tokens. Data token $i$ sees all reference tokens and the first $m_i$ data tokens, where $m_i=H$ without a mask and $m_i=i$ with a causal mask. Let $\mathcal A_{H,\Lambda}$ be the set of maps $\mu:J^H\to(0,1)^H$ that a single head can produce in this way if the visible scores in each row differ by at most $\Lambda$. Write $C_\tau(\mu)$ for the minimum circuit cost in Theorem~\ref{thrm:happpyyyy} with target $\mu_i(x)$ in place of $f(x_i)$, and let $\tau=0$ stand for pure relative error.

\begin{theorem}[Active attention]\label{thm:active-head}
Let $H\ge1$ and $\Lambda\ge2$. With or without the causal mask, one block with a single attention head, embedding dimension four and ten nonzero coefficients realizes a map $\mu^\star\in\mathcal A_{H,\Lambda}$ such that, uniformly in $H$, $\Lambda$ and $0\le\tau\le1$,
\[
 \boxed{C_\tau(\mu^\star)=\Theta(H\log(2+\beta)),}\quad\beta=\min\{\Lambda,\log(1/\tau)\},
\]
with $\beta=\Lambda$ at $\tau=0$. No map in $\mathcal A_{H,\Lambda}$ exceeds this order, and arithmetic alone attains it for $\mu^\star$. At $\tau=0$ and as $\Lambda\to\infty$, the lower bound holds for positive-cost gates alone, even at a fixed positive success probability as in Theorem~\ref{thrm:BAD_SAAAD}.
\end{theorem}

For $H=L$, $\Lambda=2^{2^L}$ and $\tau=0$ this block does $\Theta(L^2)$ scalar work, yet every circuit needs $\Omega(L2^L)$ gates. The gap of Theorem~\ref{thrm:BAD_SAAAD} thus survives when attention does the work and the outputs depend on several tokens (Appendix~\ref{app:active-head}).

\begin{proof}[Proof of Theorem~\ref{thm:active-head}]
If $s_{ij}$ denotes the score between data token $i$ and token $j$, the share of attention that falls on the reference tokens is
\[
 \mu_i(p)=\frac{\sum_{j=1}^{H}\e^{s_{ij}(p)}}{\sum_{j=1}^{H+m_i}\e^{s_{ij}(p)}}.
\]
We write down one explicit head, compare each of its outputs with a steep function of a single input, and apply Lemma~\ref{lem:rank-direct}. The lemma wants a comparison function of one input, but it lets every output of the circuit depend on all inputs. This is why the interaction between tokens does no harm.

\emph{The head.}
Take $\eta=1/2$, scalar keys, queries and values, and no feed-forward branch. With the coordinate vectors $e_1,\ldots,e_4$ of $\R^4$, embed every reference token as $e_3-e_4$ and data token $j$ as $p_j(e_1-e_2)$, and set
\[
 Q=e_1^\top,\qquad K=e_1^\top-\Lambda e_3^\top,\qquad V=e_3^\top,\qquad O=e_3.
\]
The readout returns the third coordinate at each data token. The ten nonzero coefficients are two for each kind of embedding, two for $K$, and one each for $Q$, $V$, $O$ and the readout. Layer normalization fixes the reference tokens and turns $p_j(e_1-e_2)$ into $h_j(e_1-e_2)$, where $h_j=h(p_j)$ and $h(p)=\sqrt2\,p/\sqrt{1+p^2}$. Data token $i$ therefore gives every reference token the score $-\Lambda h_i$ and data token $j$ the score $h_ih_j$. The values are one on reference tokens and zero on data tokens, so the readout is
\begin{equation}\label{eq:active-mass}
 \mu_i^\star=\frac{a_i}{a_i+c_i},\qquad a_i=\e^{-\Lambda h_i},\qquad c_i=\frac1H\sum_{j=1}^{m_i}\e^{h_ih_j}.
\end{equation}
Since $0\le h_i\le\sqrt{2/5}$, the scores in a row differ by at most $\sqrt{2/5}\,\Lambda+2/5\le\Lambda$. The factor $a_i$ falls steeply in the token's own input. The other tokens enter through $c_i$, which lies between $m_i/H$ and $\e^{2/5}m_i/H$.

\emph{The other tokens matter.}
Let $H\ge2$, $\tau=0$ and fix $p_H=1/2$. With $a=\e^{-\Lambda\sqrt{2/5}}$ and $E=\e^{2/5}$, moving all other inputs from $1/2$ to $0$ multiplies $\mu_H^\star$ by
\[
 \frac{a+E}{a+(H-1+E)/H}\ge\frac{a+E}{a+(1+E)/2}>\frac{21}{19},
\]
because $17E>25\ge21+4a$. The outputs that pass the $5\%$ test at these two inputs therefore form disjoint intervals, and no function of $p_H$ alone can pass at both. For $H=\Lambda=2$ the two values of $\mu_2^\star$ are about $0.159$ and $0.185$, and even the best common prediction misses one of them by more than $7.4\%$.

\emph{Lower bound.}
As in Appendix~\ref{app:floor-proof}, we zoom in on inputs at which the outputs are still above the floor. Let $\beta>0$, put $p_i=(\beta/\Lambda)t_i$ with $t\in J^H$, and compare with $f_i(t_i)=a_i=\exp(-\Lambda h((\beta/\Lambda)t_i))$. On $J$ we have $h(p)\le2p$ and $h'(p)=\sqrt2(1+p^2)^{-3/2}>1$. Hence $f_i\ge\e^{-\beta}\ge\tau$, and $\log f_i$ falls at rate at least $\beta$ in $t_i$. Let $I$ be the set of all $i$ with $m_i\ge H/2$, which has at least $H/2$ elements. For $i\in I$ we have $1/2\le c_i\le\e^{2/5}<3/2$, so $2/5\le\mu_i^\star/f_i\le2$, and the tolerance is at most $f_i/10$. Every passing output thus satisfies $g_i/f_i\in[3/10,21/10]\subset[1/4,4]$, which is~\eqref{eq:pass}.

All inputs of the circuit, however often it copies them, are again nonnegative linear functions of $t$. As in the proof of Theorem~\ref{thrm:happpyyyy}, the rank argument therefore goes through unchanged and the substitution costs no gates. For large $\beta$ and $r=\lfloor\sqrt{\beta/32}\rfloor$, a circuit with $s$ positive-cost gates that passes everywhere satisfies
\[
 A^s(4\e/r)^{|I|}\ge1,\qquad\text{and hence}\qquad s\ge\frac{|I|\log(r/(4\e))}{\log A}=\Omega(H\log\beta).
\]
For all other $\beta$ we look at the single input $p=0$. There $\mu_i^\star=H/(H+m_i)\in[1/2,2/3]$ for $i\in I$, and the tolerance is at most $1/20$. All inputs are zero and all bits are zero or one, so each of these outputs comes from a different paid gate, and $s\ge|I|\ge H/2$.

\emph{Passing only some of the time.}
Let $\tau=0$ and $\ell_i=m_i/H$. We now compare with $f_i=a_i/\ell_i$, whose logarithm falls at rate at least $\Lambda$. Where $a_i\le\ell_i$, we have $2/5\le\mu_i^\star/f_i=\ell_i/(a_i+c_i)\le1$, so an output that passes the $5\%$ test also satisfies~\eqref{eq:pass}. The exceptional event $a_i>\ell_i$ means $\Lambda h(p_i)<\log(H/m_i)$. Since $h(p)\ge p$ on $J$, its probability is at most $2\log(H/m_i)/\Lambda$. Averaged over $i$ this is at most $2/\Lambda$, because $\sum_{i=1}^H\log(H/i)\le\int_0^H\log(H/t)\,\dd t=H$. If the test is passed with probability $\rho_0>0$, the average success rate in Lemma~\ref{lem:rank-direct} is therefore at least $\rho_0-2/\Lambda$, and~\eqref{eq:mean} with $b=\Lambda$ and $r=\lfloor\sqrt{\Lambda/32}\rfloor$ gives
\[
 s\log A\ge H\big[(\rho_0-2/\Lambda)\log(1+r/(4\e))-\log2\big]=\Omega_{\rho_0,k,\rad}(H\log\Lambda).
\]
With arbitrary predicates we remove the exceptional event from measurable subsets of the success event and take the supremum, as before.

\emph{Upper bound for every head.}
Here we use the free predicates. At least half of the visible tokens are reference tokens, so $\mu_i\ge\e^{-\Lambda}/2$ for every head in $\mathcal A_{H,\Lambda}$. Put $\alpha=\max\{\e^{-\Lambda}/2,\tau/32\}$ and round $y_i=\max\{\mu_i,\tau/32\}$ down to $\alpha(21/20)^{j_i}$ with $j_i=\lfloor\log_{21/20}(y_i/\alpha)\rfloor$. If $y_i=\mu_i$, the relative error is at most $1/21$. Otherwise both $\mu_i$ and the rounded value lie in $[0,\tau/32]$. Since $\log(1/\alpha)\le\beta+\log32$, the integer $j_i$ has $O(\log(2+\beta))$ bits. Free predicates return these bits, and we multiply the rounded value together as in the last paragraph of Appendix~\ref{app:floor-proof}. This takes $O(\log(2+\beta))$ gates per output.

\emph{An arithmetic circuit for $\mu^\star$.}
This circuit needs no predicates. Set
\[
 T_i=\min\{\Lambda,\log(100/(\ell_i\tau))\},\qquad M_i=2^{\lceil\log_2(100T_i^2)\rceil},\qquad \varepsilon_i=1/(1000T_i),
\]
with $T_i=\Lambda$ if $\tau=0$. These numbers do not depend on $p$, so the circuit never has to compare anything. We replace each part of~\eqref{eq:active-mass} by something that a circuit can compute. The binomial series of $(1+p^2)^{-1/2}$ alternates and has decreasing terms on $J$. Let $d_i$ be the least odd integer with $2\cdot4^{-(d_i+1)}\le\varepsilon_i$. Then
\[
 \widetilde h_i=\sqrt2\,p_i\sum_{j=0}^{d_i}(-1)^j\binom{2j}{j}\Big(\frac{p_i^2}{4}\Big)^j
 \qquad\text{satisfies}\qquad(1-\varepsilon_i)h_i\le\widetilde h_i\le h_i .
\]
For the exponentials in $c_i$ a quadratic Taylor polynomial is enough. The other tokens then enter only through the prefix sums $U_m=\sum_{j\le m}\widetilde h_j$ and $Z_m=\sum_{j\le m}\widetilde h_j^2$, and we compute
\[
 \widetilde c_i=\frac{m_i+\widetilde h_iU_{m_i}+\widetilde h_i^2Z_{m_i}/2}{H},\qquad
 \widetilde a_i=\Big(1+\frac{\Lambda\widetilde h_i}{M_i}\Big)^{-M_i},\qquad
 \widetilde\mu_i=\frac{\widetilde a_i}{\widetilde a_i+\widetilde c_i}.
\]
All rows share the prefix sums. This is why the interaction between tokens costs only $O(1)$ gates per row.

For $0\le z\le2/5$ we have $0\le\e^z-(1+z+z^2/2)\le\e^{2/5}(2/5)^3/6<0.016$, and every factor $\widetilde h_j$ is too small by at most one part in a thousand. Hence
\[
 0.98\,c_i<0.984(1-10^{-3})^4c_i\le\widetilde c_i\le c_i,\qquad \widetilde c_i\ge\ell_i.
\]
If $\Lambda h_i\le T_i$, integrating $u/(1+u)\le u$ as before gives
\[
 0\le\log(\widetilde a_i/a_i)\le\varepsilon_iT_i+T_i^2/(2M_i)\le0.006,
 \qquad\text{so}\qquad 1\le\widetilde\mu_i/\mu_i^\star\le\e^{0.006}/0.98<1.05 .
\]
If $\Lambda h_i>T_i$, then $T_i=\log(100/(\ell_i\tau))$ and $\Lambda\widetilde h_i\ge(1-\varepsilon_i)T_i$. Since $(1+z/M_i)^{-M_i}$ decreases in $z$, the same estimate gives $a_i\le\widetilde a_i\le\e^{0.006}\ell_i\tau/100$. As $c_i,\widetilde c_i\ge\ell_i$, both $\mu_i^\star$ and $\widetilde\mu_i$ lie below $\tau/20$.

By Horner's rule and repeated squaring, row $i$ costs $O(\log(2+T_i))$ gates, and the prefix sums cost $O(H)$ in total. Since $T_i\le\beta+\log100+\log(H/m_i)$ and $\sum_i\log(H/m_i)\le H$, concavity of the logarithm bounds the total by $O(H\log(2+\beta))$. A shared constant connects the rows.
\end{proof}

\subsection{Forward comparison in Figure~\ref{fig:gates}}\label{app:forward}
Fix a $\G_0$-circuit $\mathcal C$ satisfying the hypotheses of \citet[Theorem~3.2]{real} on a compact box, rescaled to $[-1,1]^d$. In particular, reciprocal inputs stay bounded away from zero, as in Figure~\ref{fig:gates}(a) on $[1/2,1]^3$. The forward result applies to $\G_0$ and excludes arbitrary predicates. For the Swish MLP dictionary at tolerance $\varepsilon/4$, their theorem gives uniform absolute error at most $\varepsilon/2$, width $w=O_{\mathcal C}(1)$ and depth $O_{\mathcal C}(\log(1/\varepsilon))$.

To realize this bound in Definition~\ref{def:t}, choose $w$ large enough to pad the hidden states and input to the same width and encode $z$ by $X_\gamma(z)=\gamma(z,-z)$ with $\gamma>0$. The first $w$ coordinates of $(\sqrt\eta/\gamma)\LN_\eta X_\gamma(z)$ equal $\bar z=z/\sqrt{1+\gamma^2\|z\|_2^2/(\eta w)}$. For a layer $F(z)=\sw\bullet(Az+b)$, a block with zero attention adds $X_\gamma(F(\bar z)-\bar z)$ using $\sw(t)-\sw(-t)=t$. The decoded update $z\mapsto z+F(\bar z)-\bar z$ extends continuously to $F(z)$ at $\gamma=0$. For each fixed $\varepsilon$, continuity of the finite composition on the compact input box, including the affine readout, gives a uniform absolute difference of at most $\varepsilon/2$ between the stack and the MLP for sufficiently small $\gamma$. Adding the two errors gives a total absolute error of at most $\varepsilon$, and counting $O(w^2)$ nonzero coefficients per block gives the parameter bound.

\section{Finite-depth bounds and numerical experiments}\label{app:costs}
\subsection{Derivation of the two thresholds}
Set $k=r_\star=2$, $\eta=1/2$, $L\ge9$, $H=L$, $q=2^{L-2}$ and $n=2^q$. The Transformer evaluation schedule and the circuit computing $g_n=(399/400)F_n$ on each row cost
\[
 B_L=L\big(84(L-1)+55\big)=L(84L-29),\qquad
 C_L=1+L\big(\underbrace{1}_{\text{input}}+\underbrace{4}_{1-p}+\underbrace{q}_{\text{squarings}}+\underbrace{1}_{\text{scaling}}\big).
\]
The constant $399/400$ is shared. Unary squaring is available because $r_\star=2$. The four differences $C_L-B_L$ at $L=9,10,11,12$ are $-5336,-5489,-4146,613$, respectively.

For the lower bound we apply Lemma~\ref{lem:rank-direct} with $r=2^{q/2-3}$. Then $32r^2=n/2$ is below $n$, and $p_r=4\e/r<2^{7-q/2}$. A circuit that passes everywhere has success probability one, so~\eqref{eq:subset} with all $L$ outputs gives $3^s\ge 2^{L(q/2-7)}$. The table uses the conservative integer lower bound $s_{\rm lb}=\lceil L(q/2-7)/\log_2 3\rceil$. The explicit scaled powering cost is $C_L=1+L(q+6)$.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & $q$ & $s_{\rm lb}$ & $B_L=L(84L-29)$ & $C_L$\\
\midrule
9&128&324&6,543&1,207\\
10&256&764&8,110&2,621\\
11&512&1,729&9,845&5,699\\
12&1,024&3,824&11,748&12,361\\
13&2,048&8,342&13,819&26,703\\
14&4,096&18,029&16,058&57,429\\
\bottomrule
\end{tabular}
\end{center}
For $9\le L\le11$, $G_L\le C_L\le B_L$. At $L=14$, $G_L\ge s_{\rm lb}>B_L$, and $q/2-7$ more than doubles at each subsequent depth while $84L-29$ grows linearly. Hence $12\le\min\{L\ge9:B_L<G_L\}\le14$. This brackets the crossing for the stated budget. It does not identify the cheapest possible Transformer implementation. The comparison at $L=12$ uses the explicit circuit, whose optimality is open.

\paragraph{The effect of a floor at fixed depth.}
The table compares circuits with the Transformer budget. We can also keep $T_{14}$ fixed and change only the accuracy. Without a floor, the lower bound reads $3^s>2^{14\cdot2041}=2^{28{,}574}$, and $3^{18{,}028}<2^{28{,}574}<3^{18{,}029}$ gives $s\ge18{,}029$. With the floor $\tau=2^{-1074}$, the circuit in Appendix~\ref{app:floor-proof} costs at most $14\cdot25=350$. Hence
\[
 \frac{G_{14}}{G_{14,\tau}}\ge\frac{18{,}029}{350}>51.5.
\]
This compares two minimum circuit costs in exact real arithmetic. The Transformer budget plays no role in it.

With no more gates than the budget of $T_{14}$, a circuit almost never passes on all outputs at once. For $L=14$ and $s\le16{,}058$, Lemma~\ref{lem:rank-direct} gives, for the $5\%$ test against $T_L$,
\[
 \Prob(\text{all pass})\le 3^{16058}2^{-14\cdot2041}<2^{-3122},\qquad
 \bar\rho\le\frac{1147\log_2 3+1}{2041}<0.892.
\]

\subsection{Grid accuracy}
The rows share all coefficients and attention vanishes. For $U=\{i/256:0\le i\le128,\ i\in\mathbb Z\}$, a candidate $g$ passes against $f>0$ if
\[
 \max_{p\in U}|g(p)/f(p)-1|\le 1/20.
\]
This deterministic test gives no guarantee between grid points.
At $L=9,\ldots,13$, we evaluate $S_n$, $F_n$, and $g_n$ on $U$ at $220$, $380$, $700$, $1{,}320$, and $2{,}550$ decimal digits, respectively. Across all $645$ pairs $(L,p)$, the maxima of $|S_n/F_n-1|$ and $|g_n/S_n-1|$ are $1.47\times 10^{-43}$ and $0.0025$, unchanged to the displayed precision with $60$ extra digits.

\subsection{Binary64 arithmetic}\label{sec:binary64}

Theorem~\ref{thrm:BAD_SAAAD} assumes exact real arithmetic with unrestricted parameter precision. To isolate precision effects, Table~\ref{tab:error} separates output rounding, weight storage, and runtime arithmetic error across $20$ smaller sizes $n=2^q$ ($q=2,4,\ldots,40$), using $100$-digit evaluations of $F_n$ as the reference.

\begin{table}[H]
\caption{Failures out of $129$ inputs per size. The weights-only test uses binary64 coefficients and $100$-digit arithmetic.}
\label{tab:error}
\centering\small
\setlength{\tabcolsep}{2.6pt}
\begin{tabular*}{0.82\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Evaluation & $n=256$ & $n=1024$ & All $2{,}580$\\
\midrule
Stack at $100$ digits & $0$ & $0$ & $0$\\
Round only $F_n(p)$ & $0$ & $0$ & $1{,}865$\\
Round weights only & $129$ & $0$ & $2{,}064$\\
Full binary64 stack & $128$ & $115$ & $2{,}166$\\
\bottomrule
\end{tabular*}
\end{table}

The first tested size at which the full binary64 stack fails is $n=256$, where $F_n(p)\ge 2^{-256}$ rules out target underflow. Weight rounding alone breaks the tolerance on all $129$ grid points. At $n=1024$, the rounded weights pass in $100$-digit arithmetic, yet binary64 execution still produces $115$ failures, consistent with cancellation in the Swish differences followed by multiplication by $(100n)^2$. For $\eta=1/2$ and $L\ge10$, $n\ge 2^{256}$, so the largest update weight satisfies
\[
 \frac{2\sqrt\eta}{\log 2}(100n)^6 >2^{1536}>2^{1024}.
\]
It exceeds the largest finite binary64 value.

\subsection{Reduced-depth Swish stacks}\label{sec:reduced-depth}

In high precision, we test all prefixes of $j=0,\ldots,m$ Newton updates ($m=\lceil\log_2(1+\log_2(100n))\rceil$) followed by the original output block and readout, keeping the retained weights fixed. Each omitted update saves $20$ shared coefficients and $84$ operations per token in our budget. For $L=9,\ldots,13$, the shortest prefix passing against $F_n$ retains $m-1$ updates (Figure~\ref{fig:depth-ablation}). Among the $20$ smaller sizes of Appendix~\ref{sec:binary64}, only $n=2^{24}$ requires all $m$ updates. Retaining $\lfloor m/2\rfloor$ updates fails at all $25$ sizes.

\begin{figure}[H]
\centering
\includegraphics[width=0.56\linewidth]{Graphics/Reduced_Depth.pdf}
\caption{Grid failures out of $129$ for the original $L$ and $m=L-1$. Removing two updates causes $20$--$25$ misses near $p=1/2$.}
\label{fig:depth-ablation}
\end{figure}

\subsection{Approximating a common target at matched size}\label{app:student}
\begingroup
\begin{table}[H]
\centering
\caption{Percentage of test points failing the $5\%$ relative-error test ($|g(p)/F_K(p)-1|>1/20$). Fitted columns report the mean $\pm$ one sample SD over ten runs, rounded to two decimals. The single-token stack from Theorem~\ref{thrm:BAD_SAAAD} (Lemma~\ref{lem:overview_realization}) has $P(K)$ fixed nonzero coefficients and passes every point. The MLPs use one extra parameter for $K\ge512$ (Appendix~\ref{app:student}).}
\label{tab:student}
\footnotesize\setlength{\tabcolsep}{1pt}
\begingroup
\setlength{\aboverulesep}{0pt}\setlength{\belowrulesep}{0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cc|cccccccc@{}}
\toprule
\multicolumn{2}{@{}c|}{\textbf{Size}} & \multicolumn{8}{c@{}}{\textbf{Relative Error} (\% of test points above the $5\%$ tolerance)} \\
\midrule
$K$ & $P(K)$ & \textbf{ReLU} & \textbf{KAN} & \textbf{Polynomial} & \textbf{Rational} & \textbf{Spline} & \textbf{XGBoost} & \textbf{Swish} & \begin{tabular}[c]{@{}c@{}}\textbf{Transformer}\\[-2pt](Theorem~\ref{thrm:BAD_SAAAD})\end{tabular} \\
\midrule
2 & 89 & $0$ & $0$ & $0$ & $0.12\!\pm\!0.15$ & $0$ & $1.00\!\pm\!0.55$ & $0$ & $\mathbf{0}$ \\
4 & 89 & $0$ & $0$ & $0$ & $0.01\!\pm\!0.02$ & $0$ & $18.69\!\pm\!1.89$ & $0$ & $\mathbf{0}$ \\
8 & 89 & $1.98\!\pm\!1.75$ & $3.53\!\pm\!3.82$ & $0$ & $6.78\!\pm\!4.14$ & $0$ & $49.01\!\pm\!1.18$ & $13.60\!\pm\!7.64$ & $\mathbf{0}$ \\
16 & 89 & $40.70\!\pm\!4.71$ & $40.12\!\pm\!4.08$ & $0$ & $36.00\!\pm\!7.29$ & $0$ & $71.82\!\pm\!0.50$ & $66.08\!\pm\!6.16$ & $\mathbf{0}$ \\
32 & 89 & $74.53\!\pm\!4.66$ & $67.37\!\pm\!2.82$ & $0$ & $64.31\!\pm\!4.80$ & $0.32\!\pm\!1.02$ & $84.89\!\pm\!0.34$ & $95.59\!\pm\!0.60$ & $\mathbf{0}$ \\
64 & 89 & $88.74\!\pm\!2.08$ & $83.94\!\pm\!1.27$ & $13.48\!\pm\!0.19$ & $80.68\!\pm\!3.57$ & $6.50\!\pm\!8.89$ & $92.14\!\pm\!0.21$ & $99.30\!\pm\!0.05$ & $\mathbf{0}$ \\
128 & 89 & $96.47\!\pm\!1.78$ & $92.67\!\pm\!1.37$ & $50.78\!\pm\!0.33$ & $90.80\!\pm\!1.10$ & $76.77\!\pm\!2.38$ & $96.00\!\pm\!0.14$ & $99.79\!\pm\!0.02$ & $\mathbf{0}$ \\
256 & 89 & $99.00\!\pm\!0.61$ & $97.99\!\pm\!0.30$ & $73.68\!\pm\!0.30$ & $95.19\!\pm\!0.82$ & $96.81\!\pm\!0.60$ & $97.98\!\pm\!0.08$ & $99.92\!\pm\!0.01$ & $\mathbf{0}$ \\
\midrule
512 & 109 & $99.85\!\pm\!0.08$ & $99.47\!\pm\!0.29$ & $86.79\!\pm\!0.44$ & $97.73\!\pm\!0.33$ & $99.05\!\pm\!0.22$ & $98.82\!\pm\!0.05$ & $99.97\!\pm\!0.01$ & $\mathbf{0}$ \\
1024 & 109 & $99.98\!\pm\!0.01$ & $99.93\!\pm\!0.02$ & $95.52\!\pm\!0.02$ & $98.99\!\pm\!0.25$ & $99.91\!\pm\!0.02$ & $99.54\!\pm\!0.06$ & $99.98\!\pm\!0.01$ & $\mathbf{0}$ \\
2048 & 109 & $99.99\!\pm\!0.01$ & $99.99\!\pm\!0.01$ & $98.88\!\pm\!0.02$ & $99.68\!\pm\!0.10$ & $99.97\!\pm\!0.01$ & $99.78\!\pm\!0.04$ & $99.99\!\pm\!0.01$ & $\mathbf{0}$ \\
4096 & 109 & $100.00\!\pm\!0.00$ & $100.00\!\pm\!0.01$ & $99.70\!\pm\!0.02$ & $99.92\!\pm\!0.05$ & $100.00\!\pm\!0.00$ & $99.88\!\pm\!0.03$ & $100.00\!\pm\!0.00$ & $\mathbf{0}$ \\
\bottomrule
\end{tabular*}
\endgroup
\end{table}
\paragraph{What the experiment measures.}
For each $K=2^j$, $j=1,\ldots,12$, we train seven models on $F_K(p)=(1-p)^K$ and evaluate the one-token Transformer $S_K$ from Lemma~\ref{lem:overview_realization} with $\eta=1/2$ against the same target. The number of Newton updates and the number of nonzero coefficients are
\[
 m_K=\left\lceil\log_2(1+\log_2(100K))\right\rceil,\quad
 P(K)=20m_K+9=
 \begin{cases}89 & 2\le K\le256,\\109 & K=512,1024,2048,4096.\end{cases}
\]
This sweep gives stacks of five or six blocks. Theorem~\ref{thrm:BAD_SAAAD} uses the schedule $n=2^{2^{L-2}}$ for $L\ge9$. Since all attention branches vanish and the coefficients are shared across rows, it suffices to evaluate one row. We match the number of fitted scalars. The number of gates in a $\G$-expansion depends on the architecture.

To center $J$ at zero, we map its endpoints to $-1$ and $1$ via $x=4p-1$. The ReLU and Swish MLPs take the form
$g(p)=a+bx+\sum_{i=1}^w c_i\sigma(u_i x+v_i)$,
with $3w+2$ coefficients ($89$ for $w=29$ and $110$ for $w=36$). We count fitted coefficients for polynomials, rational functions, splines and the cubic-spline Kolmogorov--Arnold network (KAN). For XGBoost we count split thresholds and leaf values.

\paragraph{Sampling and precision.}
With $N=4096$ and independent $U_i\sim\operatorname{Unif}(0,1)$, use
\[
 \mathcal D_{\rm train}=\left\{\frac{i+U_i}{2N}:0\le i<N\right\},\qquad
 \mathcal D_{\rm test}=\left\{\frac{i}{2N}:0\le i\le N\right\}.
\]
We use the same draw (seed $20261222$) for every $K$, method and run. We compute $F_K$ by $j$ successive squarings of $1-p$ and independently evaluate the normalized Newton updates $\widehat G_p$ and the two-Swish readout $E_b(-Ku_*)$ of Lemma~\ref{lem:overview_realization}. At all $98{,}316$ input--exponent pairs, 256-bit and 384-bit MPFR evaluations of both functions agree after rounding to the 64-bit significand of the extended format. On the test grid, we also verify the rounded values of $F_K$ by exact integer arithmetic using $F_K(i/8192)=(8192-i)^K/2^{13K}$. The smallest target is $2^{-4096}\approx9.57\times10^{-1234}$. For every model we use these positive extended-precision targets for scoring, without clipping or adding a denominator offset.

For training, we round the power labels to binary64. At $K=2048,4096$ this produces $1598,2733$ zeros out of $4096$, respectively. XGBoost stores its training labels in binary32, yielding $1362,2591,3305,3690,3890$ zeros at $K=256,512,1024,2048,4096$, respectively. We check these counts on the labels read back from XGBoost. At all other tested exponents the stored training labels are positive. We also rescore the fits on $\{i/8192:0\le i\le128\}$ without retraining. All $129$ targets are at least $(63/64)^{4096}>9\times10^{-29}$ on this subset.

\paragraph{Matching the budget.}
We target $P(K)$ scalar slots per model, rounding the MLP width to the nearest integer. Polynomial and spline bases and their grids are fixed. Write $x=4p-1$, let $T_i^{\rm Ch}$ denote the Chebyshev polynomial of the first kind and let $C_d(x)=\sum_{i=0}^d a_iT_i^{\rm Ch}(x)$, with separate coefficients for each occurrence. Let $B_m$ denote a cubic spline with $m$ coefficients on $m-3$ equal spans of $[-1,1]$ in the uniform cardinal B-spline basis, extended constantly beyond the endpoints.
\begin{itemize}
\item \textbf{ReLU and Swish MLPs.} We fit $a+bx+\sum_{i=1}^w c_i\sigma(u_ix+v_i)$ with $w=29$ or $36$. Thus $3w+2=89$ or $110$. The Swish model is a smooth comparison outside the target gate dictionary.
\item \textbf{Spline and KAN.} The single spline is $B_{P(K)}$. Our spline-only Kolmogorov--Arnold network \citep{auditkan} is $a+\sum_{i=1}^4 B_{s,i}(B_{r,i}(x))$ with $(r,s)=(11,11)$ or $(14,13)$, so $1+4(r+s)=P(K)$. All eight edges have independent coefficients.
\item \textbf{Polynomial and rational regression.} The polynomial is $C_{P(K)-1}$. For $d=(P(K)-1)/2$, the rational model is $C_d/(1+C_{d-1}^2)$, with $2d+1=P(K)$ and no real poles.
\item \textbf{XGBoost} \citep{auditxgb}. For three trees with $\ell_t$ leaves we count $\sum_{t=1}^3(2\ell_t-1)$ fitted thresholds and leaf values. All runs attain their leaf caps $(16,15,15)$ or $(19,19,18)$. Tree topology and fixed hyperparameters are excluded.
\end{itemize}

\paragraph{Training.}
For the two MLPs, the KAN and the three regressors, we minimize the mean of $(g(p)-y_p^{\rm train})^2$ over the training sample using the rounded labels $y_p^{\rm train}$ and Adam \citep{auditadam}. We use $4096$ updates, uniform batches of $256$ sampled with replacement, $(\beta_1,\beta_2,\epsilon)=(0.9,0.999,10^{-8})$ and a cosine schedule from $10^{-2}$ to $10^{-5}$. For run $r=0,\ldots,9$ we use seeds $100+r$ for initialization and $1000+r$ for the shared batch sequence. We keep the final iterate and reserve the test points exclusively for evaluation. The three XGBoost rounds use squared error, a zero base score, histogram splits with $4096$ bins, loss-guided growth, learning rate $0.8$, row subsampling $0.8$, minimum child weight one, no penalty and seeds $10000+3r+t$ for $t=0,1,2$.

\paragraph{Initialization.}
MLP slopes have random signs and magnitudes uniform on $[0.5,2]$, with $v_i=-u_i z_i$ for $z_i$ uniform on $[-1,1]$. The $c_i$ are centered Gaussian with standard deviation $0.2/\sqrt w$, and $a,b$ have standard deviation $0.05$. The spline and KAN coefficients (including the KAN bias) are centered Gaussian with standard deviation $0.15$. Polynomial and rational coefficients have standard deviations $0.15/\sqrt{P(K)}$ and $0.15/\sqrt{d+1}$, respectively.

\paragraph{Evaluation.}
For any model $g$, let $y_p=F_K(p)$ and $V=\mathcal D_{\rm test}$. Define
\[
 M(g)=\frac{100}{|V|}\sum_{p\in V}\mathbf1_{\{|g(p)/y_p-1|>1/20\}},\qquad
 R(g)=\left(\frac1{|V|}\sum_{p\in V}(g(p)-y_p)^2\right)^{1/2}.
\]
For each fitted model and $Z\in\{M,R\}$ we report $\bar Z=\sum_r Z(g_r)/10$ and $s_Z=(\sum_r(Z(g_r)-\bar Z)^2/9)^{1/2}$. The variation comes from ten fits on the same sample. For the Transformer we report a single value because its weights are fixed. Its largest observed relative error over all twelve test grids is $2.50\times10^{-5}$, giving $M(S_K)=0$ throughout. Lemma~\ref{lem:overview_realization} guarantees $e(S_K,F_K)\le1/20$ in exact arithmetic. An exact circuit for $F_K$ uses one input, four gates to form $1-p$ and $j$ squarings. The circuit in Figure~\ref{fig:cost} additionally scales its output when approximating $S_n$.

\begin{figure}[H]
\centering
\includegraphics[width=.94\linewidth]{Graphics/Surrogate_RMSE.pdf}
\caption{Test RMSE $R$ against $F_K$ as $K=2^j$ grows. The shaded bands show one sample standard deviation on either side of each mean over ten fits. The Transformer has fixed weights and hence no band. The vertical scale varies across panels.}
\label{fig:rmse}
\end{figure}

\paragraph{Where the polynomial fits fail.}
All ten polynomial fits pass through $K=32$. At $K=128$ they have the smaller RMSE but miss half of the grid (Section~\ref{sec:numerics}). The ranking reverses because $\big(g(p)-F_K(p)\big)^2
   = F_K(p)^2\big(\tfrac{g(p)}{F_K(p)}-1\big)^2$.  
At $K=128$, the same relative error contributes $2^{-256}$ times as much at $p=1/2$ as at $p=0$. As Figure~\ref{fig:pointwise} shows, the polynomial's absolute error stays near $10^{-17}$ over much of $J$ while the allowed error falls from $1/20$ at $p=0$ to $2^{-128}/20\approx1.47\times10^{-40}$ at $p=1/2$. Predicting zero at $p=1/2$ adds only $2^{-256}$ to the squared error yet incurs $100\%$ relative error. All ten runs pass every test point in $[0,1/8)$ and fail every one in $[3/8,1/2]$. For fitted models, zero misses certify only the grid.

\begin{figure}[H]
\centering
\includegraphics[width=.5\linewidth]{Graphics/Pointwise_128.pdf}
\caption{Absolute error at $K=128$. The purple curve and shading give the mean and range over ten polynomial fits. Errors above the dashed line fail the $5\%$ test. The Transformer stays below it.}
\label{fig:pointwise}
\end{figure}

\paragraph{An arithmetic check.}
At $K=64$, the degree-88 polynomial class contains $F_{64}$ in exact arithmetic. The fitted polynomials miss $13.48\%$ of the test grid on average. Evaluating the same binary64 coefficients by Clenshaw's recurrence at 256 bits reduces the mean to $13.18\%$. At $K=128$ the corresponding means are $50.78\%$ and $50.60\%$. The test failures persist even with higher evaluation precision.
\endgroup

\subsection{Loss reweighting and a uniform polynomial certificate}\label{app:paired}
\paragraph{Paired refits.}
Would the fits do better if the loss looked at relative error? We trained the same seven families a second time with such a loss, at the same twelve powers and ten seeds. Training points, test endpoints, initializations, batches, schedule and budget caps are those of Appendix~\ref{app:student}, so each of these $840$ fits has a partner trained with the plain squared loss. For the positive training targets $y_i=(1-p_i)^K$ set
\[
 w_i=\frac{(m/y_i)^2}{N^{-1}\sum_j(m/y_j)^2},\qquad m=\min_i y_i.
\]
We minimized $N^{-1}\sum_i w_i(g_i-y_i)^2$. In exact arithmetic this is squared relative loss up to one positive factor. That factor can affect the Adam stabilizer and the splitting criteria of boosted trees. The held-out metric remains the fraction of test points with $|g/F_K-1|>1/20$.

\paragraph{Observed changes.}
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{ReLU misses (\%)}&\multicolumn{2}{c}{Polynomial misses (\%)}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$K$&MSE&Weighted& MSE&Weighted\\
\midrule
8&1.98&0.14&0.00&23.12\\
16&40.70&54.81&0.00&98.72\\
32&74.53&99.30&0.00&99.56\\
64&88.74&99.84&13.48&99.83\\
128&96.47&99.92&50.78&99.95\\
\bottomrule
\end{tabular}
\end{center}
The entries are averages across ten fits. Across all 840 pairs, the miss fraction decreased in 58, remained the same in 175 and increased in 607. The number passing the entire grid fell from 177 to 133. The accompanying CSVs include every paired score, sample standard deviations, fitted sizes and the other five families.

\paragraph{What the comparison can show.}
The inverse-square weights increasingly concentrate at the small-output end. Their effective sample size $(\sum_i w_i)^2/\sum_i w_i^2$ drops from 2,458 at $K=2$ to 64.94 at $K=64$, 32.40 at $K=128$ and 1.15 at $K=4096$. At $K=64$ all stored labels and weights are positive, so underflow cannot account for the large deterioration there.

Storing labels and weights in binary64 for Adam and in binary32 for XGBoost introduces additional failures. At $K\ge2048$ in binary64 and $K\ge256$ in binary32, no training point retains both a positive label and a positive weight. All weighted XGBoost fits from $K=128$ have just three leaves total. These runs no longer use the full scalar budget. The largest exponents test a numerically degenerate objective.

\paragraph{A uniform check at $K=256$.}
How well can a polynomial of this size do? For the same budget of $89$ real coefficients, write $E_{88}=\inf_{\deg Q\le88} e(Q,F_{256})$. The integers $c_0,\ldots,c_{88}$ in \texttt{polytest/coefficients.txt} define
\[
 P(p)=2^{-512}\sum_{i=0}^{88}c_i(1-p)^{88-i},\qquad
 0.000100155812<E_{88}\le e(P,F_{256})<0.000100155813.
\]
The class thus contains a polynomial that passes on all of $J$ with room to spare, and the misses in Table~\ref{tab:student} come from the fitting. We give the certificate so that the numerical optimization need not be trusted. Put $x=(1-p)^{-1}\in[1,2]$. Then
\[
 R(x)=P(p)/F_{256}(p)-1=2^{-512}x^{168}\sum_{i=0}^{88}c_ix^i-1,
 \qquad
 R'(x)=2^{-512}x^{167}\sum_{i=0}^{88}(168+i)c_ix^i .
\]
Using only integers, \texttt{polytest/verify\_extrema.py} locates $88$ disjoint sign changes of the last sum in intervals of width $2^{-64}$. Its degree is $88$, so these account for all interior critical points. At the left endpoints and the two boundary points, the residuals alternate in sign and have absolute value greater than $0.000100155812$. A polynomial with smaller error than the minimum of these $90$ magnitudes would differ from $P$ with alternating signs and hence at least $89$ distinct roots, which proves the lower bound.

For the upper bound expand $R((3+t)/2)$ in Chebyshev polynomials. The cosine coefficient formula bounds every coefficient by $2\|R\|_\infty$, and $|T_j'(\cos\theta)|=j|\sin(j\theta)/\sin\theta|\le j^2$ by continuity at the endpoints. Thus $\|R'\|_\infty\le C\|R\|_\infty$ with $C=4\sum_{j=1}^{256}j^2$. Every extremum lies within $2^{-64}$ of a sample. The script checks that the largest sampled magnitude divided by $1-C2^{-64}$ is less than $0.000100155813$. The certificate concerns exact coefficients and evaluation, independently of the precision used in the Adam fits.

\paragraph{What changes at the largest powers?}
Extended precision keeps all test targets positive down to $2^{-4096}$. At $K=4096$, binary64 rounds $2733$ of $4096$ training labels to zero and XGBoost's binary32 storage rounds $3890$ to zero. The last two rows of Table~\ref{tab:student} therefore mix optimization with underflow. As a check, we rescore the same fits on the $129$ test points in $[0,1/64]$, where every target is at least $(63/64)^{4096}\approx9.68\times10^{-29}$ (within normal binary32 range). None of the $140$ fits at $K=2048,4096$ passes this subset. At $K=4096$, polynomial misses fall from $99.70\%$ to $90.54\%$. Training precision can still affect the weights.

\section{Computational Environment and Reproducibility}\label{app:check}

\paragraph{Formal scope.}
For $H\ge1$ and $n\ge2$, let $\mathcal M_{H,n}$ be the set of feasible costs at relative error $1/20$ for $S_{n,H}$. The Lean comparison uses the inclusions
\[
 \underbrace{\mathcal W_{H,n}}_{\text{connected arithmetic witnesses}}
 \ \subseteq\ \mathcal M_{H,n}\ \subseteq\
 \underbrace{\mathcal R_{H,n}}_{\text{ordered runs with arbitrary output positions}},
 \qquad
 \min\mathcal R_{H,n}\le\min\mathcal M_{H,n}\le\min\mathcal W_{H,n}.
\]
In $\mathcal W_{H,n}$ an arithmetic graph on the $H$ inputs is followed by the test, constant and products in the proof of Lemma~\ref{lem:overview_decompilation}. These gates have the declared costs and give exactly $H$ sinks. For the second inclusion, order the vertices topologically and retain only the selected argument of each projection. The output and cost of the projection are unchanged. The resulting list has at most $\kappa$ arguments per positive-cost gate. In the relaxed model, for parent values $u$ and output $z$, the permitted paid relations include
\[
 z^r=f(u),\quad 1\le r\le B,\quad\deg f\le B,
 \qquad z\in\{u_{j_1},\dots,u_{j_b}\},\quad b\le B,
 \qquad u_1 z=1.
\]
The first relation covers polynomial gates, absolute values and radicals, the second covers maxima and real selectors, and the third covers reciprocals. Free predicates are retained. The list has the same $d_0+s$ and the same outputs. The formal comparison applies to any family of cost sets between these endpoints. The first part of the Lean development checks $\mathcal W_{H,n}\subseteq\mathcal R_{H,n}$, the explicit cost bounds and both logarithmic limits. Its scalar schedule has length $H(84m+55)$. The identification of the manuscript conventions with this comparison is given above.

The second part checks the tensor and trace estimates, the finite averaging inequality, the depth-$14$ arithmetic and both sharp ratios under explicit grid hypotheses. It also checks the restriction to the smaller interval and the uniform floor approximation. In particular, \texttt{UpperCost.uniform\_cost} bounds the explicit budget by $69H\log(2+\min\{n,\log(1/\tau)\})$. The $25$-operation bound uses a separate formula syntax. Neither upper budget is translated into the DAG type of the first part. The construction of a bounded-dimensional evaluation space from an arbitrary circuit, the full interpolation argument and the passage from finite grids to continuous uniform inputs remain paper proofs. Theorems~\ref{thrm:BAD_SAAAD} and~\ref{thrm:happpyyyy} are therefore only partially formalized. Theorem~\ref{thm:active-head} and Corollary~\ref{cor:floor-range} are not formalized.

\paragraph{Numerical experiments.}
We compute the operation counts deterministically and check the numerical references at two precisions. The \CodeHome{} includes the $840$ paired refits and the integer certificate from Appendix~\ref{app:paired}. For the $840$ fits in Appendix~\ref{app:student}, we combine twelve exponents, seven models and ten seeds using NumPy~2.3.5, SciPy~1.17.0, gmpy2~2.3.2 and XGBoost~3.5.0. All data are generated from the formulas in this paper. Our computational environment was Debian 13, Python 3.12.16, mpmath 1.3.0 and NumPy 2.3.5, on an AMD EPYC 9V74 CPU with 1 MiB reported cache and 9.73 GiB visible memory. We used no GPU.

\end{document}